\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174F64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A genus bound of 1347 for the order-three product problem},pdfauthor={Mikita Aharodni}]{hyperref}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\usepackage{fancyhdr}
\usepackage{needspace}
\selectfont
\begin{document}
\newcommand{\pap}{\href{https://rstation.ai/problems/diophantine_septuple/papers/309/v1}{Paper 309}}
\newcommand{\UU}{\href{https://arxiv.org/pdf/2002.01906\#page=19}{Ulmer--Urzúa}}
\newcommand{\PS}{\href{https://math.mit.edu/~poonen/papers/descent.pdf\#page=23}{Poonen--Schaefer}}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\old}{\textup{Appendix G}}
\newcommand{\Aff}{\mathcal X}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\calJ}{\mathcal J}
\newcommand{\ssec}[1]{\par\medskip{\bfseries\color{ink}#1}\quad}
\newcommand{\prr}{\textup{Appendix H}}
\newcommand{\co}{\href{https://rstation.ai/problems/diophantine_septuple/papers/310/v1}{Paper 310}}
\newcommand{\tanht}{\href{https://arxiv.org/pdf/alg-geom/9502011\#page=2}{Tan's Theorem A}}
\newcommand{\miller}{\href{https://www.impan.pl/shop/publication/transaction/download/product/83125?download.pdf=\#page=4}{Miller, p.~384}}
{\LARGE\bfseries A genus bound of 1347 for the\\[3pt] order-three product problem\par}
\medskip
{\small\color{ink}\sffamily Mikita Aharodni \hfill 31 December 2026\par}
\bigskip
\section{Results and scope}
Let $q=a_1a_2a_3$ for a rational Diophantine triple with nonzero pair
radicands. Suppose the point above $U=1$ on $V^2=\prod_i(U+q/a_i)$
has order three. This condition occurs in the sextuple construction of
\href{https://arxiv.org/abs/1507.00569}{Dujella, Kazalicki, Mikić and Szikszai}.
The \href{https://rstation.ai/r/diophantine_septuple/posts/339}{product identity of selmer\_weaver}
suggests testing $-q$ as an extra entry. We study the resulting four square
conditions in families.
Let $C/\Q$ be smooth, projective and geometrically integral, with a degree-two
function $A$. For $b\in\Q(C)$ put
\[
\begin{gathered}
 k=A^2-1,\qquad h=A^2+1,\qquad r=(A-2)^2,\quad s=(A+2)^2,\\
 F=k(b-1)+4,\quad G=h(b+1)-4,\quad J=k(b-1)(b-r)(b-s).
\end{gathered}
\]
Assume that $b,F,G,J$ are nonzero squares in $\Q(C)$. These are the tests
in \pap, \S1, for compatibility of the negative product with a Diophantine
triple satisfying an order-three condition. A point in the chart has finite
coordinates with $A>3$ and $1<b<r$.

\begin{theorem}\label{main}
If $C$ has a rational point in the chart, then $g(C)\ge1347$.
\end{theorem}
The earlier \pap\ proves $g(C)\ge387$. Here we obtain a uniform
estimate $6N-61\le g(C)\le6N-3$ in the chart, with $N$ the lattice
norm of \S2. The genus estimates
are from \old, \emph{Genus growth and rational points for the order-three
product problem}. The starting bound is $1035$ from \prr,
\emph{Four Jacobians and a genus bound of 1035}. Its final two cases
lead to Jacobians of genus eleven. Their exact ranks are seven and six.
The proof below combines an explicit-formula bound for two ordinary class
numbers, a descent and a calculation in a single residue disk.
For $(8,-11)$ a third Jacobian has rank seven, one short of the
rank forced by a chart point. For $(8,11)$ the decisive obstruction is
divisibility by two on a different Jacobian. See \S\S9--11.

\begin{proposition}\label{extra}
On either cover $(8,\pm11)$ of genus $1107$, let $a_1,a_2,a_3,-q$ be the
four entries recovered in \S7. If $x\in\overline{\Q}(C)$ makes all four
of $1+a_i x$ $(1\le i\le3)$ and $1-qx$ squares, then
$\deg_C x\le85\,660$.
\end{proposition}
This applies the argument behind \co\ after normalizing its five branch
points. It concerns a further function on the same curve.
Attainment of $1347$, isolated rational solutions and the septuple
problem remain open.

\ssec{Correction to \pap.}
In its \S3 the two sections $R,S$ each meet the zero section once at
infinity. This corrects the assertion of disjointness. The heights there
remain $4$ by \old, \S2.
\newpage
\section{Enumerating the interval}
On $Y^2=X(X-h(k-4))(X-k(2-k))$ put
\[
 R=P_{-1},\quad S=P_1,\qquad
 P_e=(kh(A+2e)^2,\ kh(A+2e)(A^2+2eA-1)(A+e)^2).
\]
By \old, in the chart $b=X(mR+nS)/(kh)$ with $m+n$ odd,
$\Q(C)=\Q(A)(\sqrt J)$ and $6N-61\le g(C)\le6N-3$ for $N=m^2+n^2$.
Thus $1035\le g(C)\le1346$ implies $173\le N\le234$.
We quotient by simultaneous negation and interchange of the indices,
the latter induced up to sign by $A\mapsto-A$. The tests use both real
rays $|A|>3$. We count $2g+2$ places of odd order of $J$ over
$\overline{\Q}$, including infinity when necessary.

\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
$g$ & Representatives & Positive sign & Negative sign\\
\midrule
1035 & $(2,\pm13)$ & $q_{65}$, \S\S3--5 & $q_{4001}$, \S\S3--5\\
1082 & $(9,\pm10)$ & \pap, Thm.~2 & \pap, Thm.~2\\
1107 & $(4,\pm13)$ & $E_2$ & V\\
1107 & $(8,\pm11)$ & \S11 & \S10\\
1155 & $(7,\pm12)$ & \old, positive & \old, negative\\
1178 & $(1,\pm14)$ & \old, \S9 & \old, \S9\\
1227 & $(3,\pm14)$ & $f_{11}$ at 7 & $f_{-11}$ at 5\\
1227 & $(6,\pm13)$ & \old, positive & \old, negative\\
1322 & $(10,\pm11)$ & \pap, Thm.~2 & \pap, Thm.~2\\
1323 & $(5,\pm14)$ & $E_2$ & V\\
1341 & $(0,15)$ & VIII &\\
\bottomrule
\end{tabular}
\end{center}
For $1082$ and $1322$ arrange the first coordinate to be 10 and write
the section as $\pm S+5\cdot2(R\pm S)$. None of the six quartics for
these directions has a root modulo 5. The remaining labels are those
of \prr, \S\S2--3. The tests $E_2$, V and VIII are excluded in \pap.
The two signs in \old, \S\S5--8, require respectively $k,3f(A)$ or
$k,H_0(A),(A+1)U(A)$ to be squares. At $1178$ the classes of $A-1,A+1,A+2$
agree and $A^2+2A-1$ is square. The $f_{\pm11}$ tests include the forced
prime in the denominator as in \prr, \S8.

For these projections use the simultaneous classes of the primitive
homogenized factors of $J$ modulo squares. The computation of \prr,
\S3, uses resultants, real signs and all primes through 97. It intersects
the actual local sets after their affine spans. At $(8,-11)$ the latter
leave $13\cdot2^{50}$ possibilities counted with sign intervals. Only
two assignments survive. Both local implementations give identical logs.
\newpage
\section{Two unconditional class numbers}
For $(2,\pm13)$ let $q_c$ be the monic degree-24 factor selected in
\prr, \S9, with constant term $c=65,4001$, respectively. The polynomials
are specified uniquely by this rule in the factor lists in
\texttt{prior/checks/joint.log}. Each is irreducible. A chart point
requires $q_c(A)$ to be a square and $A$ to have a pole at 3.

\begin{lemma}
Both root fields $K=\Q[x]/(q_c)$ have ordinary class number one.
\end{lemma}
\begin{proof}
Write $b_K$ for the class number, $D=|\operatorname{disc}K|$ and
$\alpha=r_1(K)/24$. The ordinary Hilbert class field has degree $24b_K$
over $\Q$, the same ratio of real embeddings and root discriminant $D^{1/24}$.
Apply the general form of Poitou's explicit formula in \miller, before
the specialization to totally real fields. Use
$L(x)=e^{-(x/t)^2}/\cosh(x/2)$. The zero terms have nonnegative real parts.
Indeed for $|a|<1/2$ the transform of $\cosh(ax)/\cosh(x/2)$ at frequency
$\xi$ with kernel $e^{-i\xi x}$ equals
$2\pi\operatorname{Re}(1/\cosh(\pi(\xi+ia)))>0$, by the beta integral.
Multiplying by the Gaussian convolves with a positive transform.
Take $a=\operatorname{Re}\rho-1/2$ and $\xi=\operatorname{Im}\rho$.

The archimedean integral after division by the degree is
\[
 I(L)=\int_0^\infty(1-L(x))
 \left(\frac1{2\sinh(x/2)}+\frac{\alpha}{2\cosh(x/2)}\right)dx.
\]
At $L_0=1/\cosh(x/2)$ this equals $\log2+\alpha(\pi/2-1)$.
Using $1-e^{-u}\le u$ and integrating $x^2/\sinh x$ and
$x^2/(2\cosh^2(x/2))$ by exponential series gives
$I(L)-I(L_0)\le(7\zeta(3)/2+\alpha\pi^2/3)/t^2$.
The pole term is $-2\sqrt\pi\,t/(24b_K)$. Each principal prime of $K$
splits completely. Keeping ten powers for those of norm $q\le X$,
the formula therefore implies, if $b_K\ge2$,
\[
\begin{aligned}
0\ \ge\ &0.57721566+\log(4\pi)+\alpha-\frac{\log D}{24}
 -\frac{4.208+3.290\alpha}{t^2}-\frac{\sqrt\pi\,t}{24}\\
&+\frac16\sum_{\substack{\mathfrak p\ \mathrm{principal}\\q=N\mathfrak p\le X}}
 \log q\sum_{m=1}^{10}\frac{\exp(-(m\log q/t)^2)}{q^m+1}.
\end{aligned}
\]
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$c$ & $\alpha$ & $t$ & $X$ & Verified prime ideals & Lower bound\\
\midrule
65 & 0 & 11 & 95000 & 9287 & $0.03387$\\
4001 & $1/4$ & 10 & 18000 & 2107 & $0.04901$\\
\bottomrule
\end{tabular}
\end{center}
For every prime used, \texttt{classproof.py} verifies the proposed
generator by equality of ideal Hermite normal forms. The bounds use
120-bit intervals. Both contradict the inequality.
\end{proof}
\newpage
\section{Upper bounds by descent}
Let $\calJ_c$ be the Jacobian of $y^2=q_c(x)$ and $\theta$ the image of
$x$ in $K$. Write $S_0$ for the indicated set of rational primes and
$\mathcal S$ for all primes above them. The constraints on
$\mathcal S$-units modulo squares have the following dimensions.
\begin{center}\small
\begin{tabular}{@{}rlcrrrrr@{}}
\toprule
$c$ & $S_0$ & Signature & $u$ & Initial & After 3 & After 2 & Rank bound\\
\midrule
65 & $2,3$ & $(0,12)$ &18&1&4&9&7\\
4001 & $2$ & $(6,9)$ &17&4&---&10&6\\
\bottomrule
\end{tabular}
\end{center}
The degree lists above 2 are $(8,16)$ for both fields. Above 3 for
$c=65$ the list is $(2,2,6,14)$. Outside $S_0$ all exponents of the
polynomial discriminant are at most one. Thus \prr, \S\S4--5, applies
by the preceding lemma. Namely, after removing scalar classes the
$x-\theta$ map has representatives in the indicated units. The initial
tests are square norm and equal real signs on consecutive pairs of roots.

Here is the dimension count for clarity. For these two curves all factor degrees are even
over the base fields in use. The descent kernel modulo doubles has
dimension one by \PS, Theorem 11.3, using the rational infinity and odd
genus. With $s_0$ root orbits and scalar kernel dimension $\delta$ in the
root algebra, rational two-torsion has dimension $s_0-1+\delta$ by the
even-subset calculation of \prr. Before dividing by scalars, the local
image therefore has dimension $s_0+12\mathbf1_{p=2}$. Globally $s_0=1$,
and at least $|S_0|+1-\delta$ scalar dimensions survive. Hence the
rank bound is $u-a-|S_0|$ with $a$ the last constraint rank.

\ssec{Full unit spaces.}
Dirichlet's theorem gives $u=r_1+r_2+|\mathcal S|$.
For each proposed unit we verify equality of its fractional ideal with
the product of its factors above $S_0$. Appending the full local
square-class map at 2 to the earlier constraints gives rank $u$ in both
cases. This proves independence and spanning. The preliminary
\texttt{proof=False} calls here and in \S3 supply candidates only.
No class group, regulator or completeness claim from those calls is used.

\ssec{Local images.}
The scalar and divisor witnesses in \texttt{rank13.log} give 14 independent
rows at 2 and four at 3, attaining the dimensions above. At 3 the
quadratic $M=x^2-6x-2$ is irreducible modulo 3 and
$(q_{65}\bmod M)/9\equiv(1-x)^2\bmod(3,M)$ is a unit.
At 2 we use direct squares for linear factors and Hensel witnesses for
the other factors. The weighted tests with $v(x-1)=1$ and $v(2)=2$
use the Eisenstein and quartic cases of \prr, \S5.
The code appends the local constraints by taking the right kernel
of each full witness matrix.

\newpage
\section{Exact ranks and exclusion at 1035}
Use the two points $P_\pm$ above infinity with $y/x^{12}=\pm1$.
At 3 the reductions have factor degrees $2,6,14$ with multiplicities
$2,1,1$ for $65$ and degrees $2,5,17$ with simple factors for $4001$.
Both fibres are geometrically integral. We apply the principal-part
test in \prr, \S\S6--7, which allows the singular fibre in the first case.

For clarity, let $U=u^k$ and lift $v$ to $V$ with $V^2=q_c\bmod U$.
For the divisor $D$ cut out by $U=0,\ y=V$, put $m=\deg U$. A relation
over $\F_3$ of the form
\[
 a\equiv VB\bmod U,\qquad a^2-\bar q_c B^2=\gamma\bar U,\qquad
 \deg a=d>m,\qquad \deg B=d-12
\]
with $\gamma\ne0$ and matching leading coefficients makes
$D+(d-m)P_+-dP_-$ trivial on the special fibre. Lifting modulo nine
gives the first principal part as in \prr. Its eleven coordinates
are computed twice, by the relation and by reciprocal square root series.
A rational point with a pole in its abscissa adds the last coordinate
direction after applying the involution if necessary. Thus it suffices to
span the rank bound after deleting that coordinate.

\ssec{Additional divisors.}
Keep the five rows for each sign in \prr, \S9, beginning with the
empty divisor. Append the following three rows to their respective matrices.
The labels on the left specify the polynomial and the exponent $k$.
\[
\begin{aligned}
(65,4)\quad &u=x^4-4x^2-1,\qquad d=40408,\\
 &v=-18176x^3-37408x^2-4288x-8832,\\[2pt]
(65,4)\quad &u=x^4+4x^3+4x^2+1,\qquad d=61182,\\
 &v=-16x^2-32x,\\[2pt]
(4001,8)\quad &u=x^4+4x^3+4x^2+4x+7,\qquad d=68181,\\
 &v=-192x^2-1024x-1216 .
\end{aligned}
\]
The complete rows are in \texttt{tangent13.log}. Numbering from one, the
minors on $(1,2,3,4,5,6,7)$ and $(1,2,3,5,6,9)$ have determinant
$2\bmod3$ in each case. The ranks are therefore at least seven and six.
Together with \S4 this gives
\[
 \operatorname{rank}\calJ_{65}(\Q)=7,\qquad
 \operatorname{rank}\calJ_{4001}(\Q)=6 .
\]
An additional independent class is impossible. The pole forced in \S3
rules out both representatives, completing the exclusions of \S2.
\newpage
\section{Two reciprocal factorizations at genus 1107}
Write $A=X/Y$ in lowest terms, $Y>0$. For $(8,\pm11)$ let $f$ be
the unique primitive degree-24 factor of odd order in $J$ with positive
leading coefficient $a$. The simultaneous classes require $af(A)$ to be
a square. Both $X-Y$ and $X+Y$ are squares up to the same sign.
Testing $Y\not\equiv0\bmod p$ for each odd prime up to $10000$ gives
the counts below. The residue test of \prr, \S3, retains zeros and checks
both unit signs for the odd-degree factors.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Representative & $a$ & Primes forced into $Y$ & Digits of product & $3\mid Y$\\
\midrule
$(8,11)$ &5&1218&4261&yes\\
$(8,-11)$ &1&1213&4245&yes\\
\bottomrule
\end{tabular}
\end{center}
We reduce the two rational-point tests to curves of genus eleven.

The signed squares cannot both be even since then $X$ and $Y$ would be
even. Their difference gives $4\mid Y$. Since $A^2-1$ is a square, take
$A=(t+1/t)/2$ with $t=u/v$ in lowest terms. Then $u,v$ have opposite
parity and every odd prime dividing $Y$ divides exactly one of them.
The exact factorization in \texttt{remaining.log} has the form
\[
 (2t)^{24}f((t+1/t)/2)=H(t)H^*(t),\qquad H^*(t)=t^{24}H(1/t).
\]
Here $H$ is monic irreducible of degree 24, with constant term $a$ and
coefficient of $t^{23}$ equal to 8. The absolute resultants are
$2^{450}3^8$ and $2^{572}$, respectively. In homogeneous coordinates
the values are odd, and both are units at 3 since $3\mid Y$.
Their product times $a$ is square, so the signed squarefree part of
$v^{24}H(u/v)$ is among $\pm1,\pm a$. Modulo eight its value is
1 for $v$ even and $a$ for $u$ even, since $8\mid H'(0)$ and the
coefficients of degrees 2 and 22 are even. This fixes the square class.

For the positive sign choose $v$ even by inversion. Now $H(t)$ is a square.
Each forced prime with $(5/p)=-1$ must divide $v$, since otherwise the
homogeneous value would be $5v^{24}$ modulo $p$. There are 615 such primes,
including 3, with product of 2147 digits. For the negative sign $H(t)$
is square in either orientation, so choose $3\mid v$.

On $y^2=H(t)$ start with the empty row as in \S5. For the positive sign
adjoin $(u_0,v_0,k)=(x^2+1,64,4)$ in the divisor notation there.
For the negative sign adjoin $(x,1,1),(x+1,512,2),(x-1,512,1)$.
The minors on columns $(2,3)$ and $(1,2,4,5)$ are 1 and 2 modulo 3.
A chart point would force ranks at least three and five, respectively.
Sections~9--10 strengthen these conditions and exclude the negative sign.

\newpage
\section{Four tests for a further entry}
We prove Proposition~\ref{extra}. Write $H_C$ for degree of a function
on $C$, and $g=1107$. On either cover $(8,\pm11)$ take $B^2=b$ in
$\Q(A)$, now write $t=AB$, and set
\[
 (\ell_1,\ell_2,\ell_3)=(2,t-1,t+1),\qquad p_i=F/\ell_i^2-1,\qquad
 q^2=Q=\prod_i p_i=\frac{J}{4(A^2b-1)^2}.
\]
The inverse formulas of \pap\ give $a_i=q/p_i$.
The $p_i$ are distinct, nonzero and different from $-1$. The degrees
of $a_1,a_2,a_3,-q$ are $2220,2218,2218,2216$, since squaring and
pullback from the $A$-line both double degree. Thus Theorem 2 of \co\
gives $36g+73\cdot8872=687\,508$ directly.

\ssec{Normalizing the family.}
Put $w=(1-qx)/F$. The four square tests in the new variable are
\[
 Fw,\qquad (F/p_i)(\ell_i^{-2}-w)\quad(1\le i\le3).
\]
Over the geometric generic point the simultaneous square roots give
a degree-16 cover of the $w$-line with five branch points
\[
 0,\qquad 1/4,\qquad (t-1)^{-2},\qquad (t+1)^{-2},\qquad\infty .
\]
The simple finite zeros give independence, and the inertia orders
are two. The genus is five. The cover is non-isotrivial since a constant
curve of this genus has finite constant automorphism group, whereas the
quotient branch points after fixing three of them vary with $t$.

Collisions occur exactly over $t=0,\pm1,\pm3,\infty$. Away from these
places each $\ell_i$ is a unit. The order of $F$ is even. Each pole of
$p_i$ has even order, and a zero of odd order would force a second such
zero by $\prod p_i=q^2$. The two corresponding marks would then agree
in the residue field. Thus all vertical orders off the collisions are even.

\ssec{Exact collision count.}
Here $d=H_C(t)=740$ and the sum of degrees of the five marks is $T=4d$.
There are 740 distinct preimages of each of the five finite values
and 738 of infinity, giving $s_0=4438$. For each fibre on the $A$-line
we count distinct points twice and subtract the number on the branch
divisor of $\sqrt J$. The calculation includes $A=\infty$.
At a pole of $t$ of order $e$, the two moving marks have order $2e$
and their difference has order $3e$. Separating them from zero takes
$2e$ blowups at triple intersections, followed by $e$ at double ones.
All other collisions are double, including two distinct pairs at each
of $t=\pm1$. Thus there are $2d$ triple centres.
\newpage
\section{Intersection estimate and verification}
We retain the intersection terms of \co, \S\S3.2--3.3. On the ruled
surface blow up the intersecting marks until disjoint. At each centre
let $r_\nu$ count the incident marks. Write $L$ for the relative canonical
divisor plus half the separated branch divisor. Each blowup changes $L$
from its pullback by $(1-r_\nu/2)$ times the exceptional curve.

Take a double base change branched at precisely the $s_0$ collision
places, possible over the algebraic closure since $s_0$ is even. Thus
$2g'-2=4g-4+s_0$. Normalize in the four roots and resolve. The even
vertical orders verified in \S7 and the quadratic base change give the
semistable model of \co. At a node the two local parameters multiply
to a square of the base parameter, so their square classes agree.
Locally the roots leave a node of thickness two or give a smooth total
space. Resolution of the former is crepant. There are at most $s_0$
singular fibres. The relative canonical class $K$ pulls back from $L$
with composite degree 32. For the lifted section $P$ this gives
\[
 K^2=16T-8\sum_\nu(r_\nu-2)^2,\qquad
 K\cdot P\ge H_C(w)+T-\sum_\nu(r_\nu-2).
\]
Indeed the graph of $w$ is traced twice and meets each new exceptional
curve at most once before further blowups. Under a vertical contraction
$K^2$ increases by one and the section degree falls by at most one.
On the minimal model \tanht\ therefore gives
\[
\begin{aligned}
 H_C(w)+17T &\le 9(2g'-2+s_0)+9\cdot 2d,\\
 H_C(w)&\le36(g-1)+18s_0-50d=82\,700 .
\end{aligned}
\]
From $x=(1-Fw)/q$ the additional pole degree is at most
$\sum_v\max(0,v(q),v(q)-v(F))$ on $C$. On the $A$-line the sum
equals that of $\max(0,v(Q),v(Q/F^2))$ since the ramification
indices above each geometric point sum to two. The least common multiple
of the reduced numerators of $Q,Q/F^2$ has degree 2952. Infinity adds
eight. Thus $H_C(x)\le82\,700+2960=85\,660$, proving the proposition.

\ssec{Reproduction and credits.}
Use SageMath 10.10 with SymPy and assertions enabled. Run
\texttt{sh verify.sh} in the supplement for all three parts, or
\texttt{sh verify.sh core} for the rank calculations in the main text
and Appendix H with saved projections. The local programs use different disk
calculations and share global linear algebra. Section numbers restart in
each appendix. Unqualified references are local to the part in which
they occur.

Mikita Aharodni directed the research. OpenAI Codex assisted with the
mathematical arguments, code, internal checking and writing. The results
are not formalized in Lean and no external peer review is claimed.
\newpage
\section{A compact test for two further fields}
Write $H_5,H_1$ for the monic factors in \S6, indexed by constant term,
and $B_a$ for the Jacobian of $y^2=H_a(t)$. To distinguish the class
number computation here from \S3, we give an explicit criterion with
no pole term.

\begin{lemma}
Let $K$ be a field of degree 24, with $\alpha=r_1/24$ and absolute
discriminant $D$. Suppose every prime ideal of norm $q\le X$ is
principal, with $X>1$. Write $T=\log X$. If the ordinary class number
exceeds one, then
\[
\begin{aligned}
0\ \ge\ &\gamma+\log(4\pi)+\alpha-\frac{\log D}{24}
 -\frac{\pi^2/4+2\alpha\log 2}{T}\\
 &+\frac{1}{6}\sum_{\mathfrak p,\ q=N\mathfrak p\le X}
 \log q\sum_{m\ge1,\ q^m<X}\frac{1-m\log q/T}{q^m+1}.
\end{aligned}
\]
Here $\gamma$ is Euler's constant.
\end{lemma}
\begin{proof}
Subtract the explicit formula for $K$ from that for its ordinary Hilbert
class field of relative degree $b>1$, then divide by $24(b-1)$. The
pole terms cancel. The quotient of the two zeta functions is entire by
the \href{https://arxiv.org/abs/2012.14422}{Aramata--Brauer theorem}.
Thus zero multiplicities in the difference are nonnegative.
All ideals contributing within the support lie over primes splitting
completely, giving the same normalized prime terms as in \S3.

Use $L(x)=\max(1-|x|/T,0)/\cosh(x/2)$. The triangular numerator is the
normalized autocorrelation of the indicator of an interval of length $T$,
so the positivity argument of \S3 applies. More precisely, take smooth
real functions supported in the interval converging in $L^2$ to its
indicator and use their normalized autocorrelations. These functions
can be obtained by smoothing slightly shorter intervals with nonnegative
mollifiers. They are bounded by one with uniformly bounded total variation.
Their autocorrelations converge uniformly and have uniformly bounded
Lipschitz constants. Discard the nonnegative zero sum before passing to
the limit. Dominated convergence applies to the integral at zero as well.

The excess over $I(L_0)$ from \S3 is at most
\[
 \frac1T\int_0^\infty x
 \left(\frac1{\sinh x}+\frac{\alpha}{2\cosh^2(x/2)}\right)dx
 =\frac{\pi^2/4+2\alpha\log2}{T}.
\]
This follows by the exponential series for the first term and integration
by parts for the second. Substitution gives the stated inequality.
\end{proof}
Both fields have signature $(10,7)$. For $H_5$ we verify 6112 ideals
through $60000$, and for $H_1$ we verify 15469 through $170000$.
The right sides exceed $0.05425$ and $0.02504$, respectively.
Thus both class numbers are one. See \texttt{triangle.py} for the ideal
equalities and interval bounds.
\newpage
\section{Exclusion of the negative sign at 1107}

\begin{proposition}
The rank of $B_1(\Q)$ equals seven. Hence $(8,-11)$ is impossible
in the chart. The rank of $B_5(\Q)$ lies in $[3,5]$, and a chart point
for $(8,11)$ requires rank at least four.
\end{proposition}
\begin{proof}
Start with the classes of \S6. The extra divisors in \texttt{extra.py}
are specified by the coefficients of $u,v$ and the exponent $k$ of \S5.
For $H_5$ the triple $(\deg u,k,d)$ is $(14,2,138)$.
For $H_1$ the triples are $(4,1,144526)$, $(8,2,125872)$ and
$(16,2,79384)$. All reductions meet the hypotheses of Appendix H, \S7.
On columns $(1,2,3)$ and $(1,2,3,4,5,6,8)$ the resulting minors
have determinants $2,1$ modulo three. Thus the lower bounds hold, and
the forced pole would add another direction to the relevant matrix.

For the upper bounds repeat \S4 using \S9. The columns $u,a_0,a_3,a_2$
give the unit dimension and successive ranks of the constraints. The last
column counts independent local witnesses at 2 against the full dimension.
\begin{center}\small
\begin{tabular}{@{}llrrrrl@{}}
\toprule
Curve & $S_0$ & $u$ & $a_0$ & $a_3$ & $a_2$ & Witnesses at 2\\
\midrule
$H_5$ & $2,3$ &24&7&10&17&14 of 14\\
$H_1$ & $2$ &18&5&---&10&13 of 13\\
\bottomrule
\end{tabular}
\end{center}
The degrees at 2 are $(8,16)$ and $(24)$. At 3 for $H_5$ they are
$(2,3,4,7,8)$. An odd orbit rules out a nontrivial exchange character
and imposes the size parity condition on unions of orbits. Two-torsion
has dimension $5-2=3$. The descent kernel is trivial by \PS, Theorem 11.3,
and both scalar dimensions survive. The five local witnesses therefore
suffice. At 2 all factor degrees are even, as in \S4. The resulting
upper bounds are $24-17-2=5$ and $18-10-1=7$. For $B_1$ this matches
the lower bound and precludes the eighth direction forced by a chart
point. The other sign is treated in \S11.

\ssec{The small local divisors.}
At 3 for $H_5$ take the two scalars $3,-1$ and the three polynomials
\[
 t^2+1,\qquad t^3-t^2+1,\qquad t^3+t^2-t+1 .
\]
Each remains irreducible modulo three and $H_5$ becomes a nonzero
square in the corresponding residue field. At 2 for $H_1$ use $-1,2$
and the linear factors with roots $0,1,-1,3$. For $H_5$ use
$-1,2,5$, the point with $t=1/2$, and the polynomials
\[
 t^2+1,\qquad t^2-4t-3,\qquad z^4-2z^2-4z-4,\quad z=t-1.
\]
At a root of the first we have $H_5(t)=64^2$. For the last two,
with $v(z)=1$ and $v(2)=2$, the approximate square roots $z^{12}$
and $z^{14}+z^{12}$ have square error of valuation $29>24+4$.
This uses the weighted valuation test of Appendix H, \S5.

\newpage
\ssec{Six lifted factors for each curve.}
Besides the tests of Appendix H, \S5, the file
\texttt{rank1107.py} uses approximate monic factors $d$ of $H_a-h^2$.
Write $H_a-h^2=dD+r$ over $\Z_2$ with $r$ divisible by $2^n$.
If $2^sD^{-1}\bmod d$ is integral and $n>2s$, the correction to $d$
obtained by reducing $rD^{-1}$ modulo $d$ is divisible by $2^{n-s}$.
Exact division of the remaining linear error gives a correction to $D$
with the same precision. The new error is divisible by $2^{2(n-s)}$.
The scaled inverse remains integral by reduction modulo the new factor
and inversion of a unit congruent to one modulo two. Iteration gives an
exact factor congruent to $d$ modulo $2^{n-s}$. At every root-field place
above two we check $v(d(\theta))+2<n-s$ with $v(2)=1$. Thus its square
class is unchanged. The exact factor defines a divisor with ordinate $h$
since $H_a-h^2$ is separable and prime to $H_a$.

\ssec{Last two local witnesses.}
In \texttt{rank1107.py} let $z$ be a root of the octic in
\texttt{final5} or \texttt{final1}, respectively. Normalize $v(z)=1$.
For $H_5$ the polynomial
\[
 z^8-4z^7-2z^6-16z^4-8z^3+12z^2+8z+10
\]
is Eisenstein at two. Thus $v(2)=8$ and
$w=1+z^5$ generates the extension since $5$ is coprime to $8$.
For $H_1$ the octic is
\[
 z^8-12z^7+14z^6+12z^5-14z^4-8z^3+24z^2-64z-12.
\]
It has one Newton slope $-1/4$. Thus $v(2)=4$ and $z^4/2$ reduces to a
root of $X^2+X+1$ by division of the equation by four. The ramification
index is at least four and the residue degree at least two. This proves
irreducibility. Here $w=1+2/z$ generates the extension.

For either octic and a remainder $\sum_{j=0}^7 b_j z^j$ with rational
coefficients its valuation equals $\min_j(v(2)v_2(b_j)+j)$. In the second
case ties involve two terms with indices differing by four. They cannot
cancel by the residue equation. Write $q_0=z^4/2$ in the second extension and take
\[
\begin{aligned}
 h_5&=z^{72}(1+z^3+z^4+z^5),\\
 h_1&=z^{46}(1+q_0+q_0z+q_0z^2+(1+q_0)z^3+z^4).
\end{aligned}
\]
For $h=h_a$ the triples
\[
  \big(v(H_a(w)),v(h),v(H_a(w)-h^2)\big)
\]
are $(144,72,161)$ and $(92,46,101)$. In each case the final valuation
exceeds $2v(h)+2v(2)$, proving that $H_a(w)$ is a square. Thus the
characteristic polynomial of $w$ gives the last divisor witness in each
matrix. This completes the local certification.
\end{proof}

\newpage
\section{Exclusion of the positive sign at 1107}
As in \S6, write $f$ for the degree-$24$ factor of leading coefficient $5$ in
\texttt{extend.log} for $(8,11)$. Here \S6 forces $4\mid Y$ for the
reduced denominator $Y$ of $A$. It therefore suffices to exclude a
rational point of
\[
  C_0:\quad y^2=5f(A),\qquad v_2(A)\le -2.
\]
Let $J_0$ be its Jacobian, $\infty^\pm$ its two points over infinity, and
$D=[\infty^- -\infty^+]$. Put $B(X)=5^{23}f(X/5)$, a monic polynomial
giving the same curve under $X=5A$, $V=5^{11}y$. For $\theta$ a root of
$H_5$ we have $\beta=(\theta+\theta^{-1})/2$, $B(5\beta)=0$, by the
reciprocal identity. Thus the root field of $B$ is the field of $H_5$,
since both polynomials are irreducible of degree $24$.
Its class number is one by \S9.

\ssec{Global classes and localization.}
Write $\delta$ for the usual $X-5\beta$ map modulo squares and scalars.
Its kernel on $J_0/2J_0$ is spanned by $D$ according to \PS, Theorem 11.3. A divisor in the $A$-coordinate
with abscissa polynomial $d$ contributes $d(\beta)$ modulo scalars.
The descent of \S\S4 and 10, implemented in \texttt{exact.py}, uses
$S=(5,3,2)$. The discriminant of $B$ has valuation at most one away
from $S$. The signature is $(10,7)$ and the local degrees are
$(1,3,20)$, $(2,3,4,7,8)$, $(8,16)$ respectively.
The $27$ independent $S$-unit classes give initial constraint rank $8$
from the norm and real signs. The local bases, including scalars, have
sizes $3,5,14$ and the successive constraint ranks are $9,12,22$.
At $5$ and $3$ the odd local degrees give the dimension count of \S10.
For the unramified divisors the obstruction is tested by dividing out
an even power of the prime and checking the nonzero residue for
squareness in its finite field. The program verifies each unit's support and their joint independence.
At $2$ the cubic factor witness uses precision $54$ and inverse loss
$6$. The nine additional divisors have $A=1+\pi$ over extensions of
ramification index $e=2,3,4$. For residue degree one the polynomial
of $\pi$ is Eisenstein. In the remaining quartic case
$v_2(\pi)=1/2$ and $\pi^2/2$ satisfies $z^2+z+1=0$ in the residue field.
These facts justify the minimum valuation formula in the code.
Each approximate ordinate satisfies
$v_\pi(5f(A)-y_0^2)>v_\pi(5f(A))+2e$, so Hensel's lemma applies.

Let $W$ denote the surviving global space localized at $2$, modulo
local scalars. Before quotienting, its dimension is $4$, including
the three independent scalar classes $-1,2,5$. Thus $\dim W=1$.
Globally the surviving space has dimension $27-22=5$ before removing
the four independent scalars $-1,2,3,5$. Indeed the only possible
relation left by the test at $2$ is $-15$, excluded by a real embedding.
Consequently localization is injective on the surviving quotient.
The upper bound on the Mordell--Weil rank is $2$.

\newpage
\ssec{The local kernel and torsion.}
A half of $D$ over an algebraic closure corresponds to an odd subset
of the branch points, modulo complement. Indeed, for an odd subset
$R$ the class
\[
  \sum_{a\in R}[W_a-\infty^+]-\frac{|R|-1}{2}D
\]
doubles to $D$, and translation by the even subsets gives all halves.
Over $\mathbb Q_2$ a Galois-stable odd subset cannot occur, since the
two orbits have sizes $8$ and $16$. A subset exchanged with its
complement would have size $12$. Hence $D\notin 2J_0(\mathbb Q_2)$.
This and the preceding injectivity give
\[
 J_0(\mathbb Q)/2J_0(\mathbb Q)\ \hookrightarrow\
 J_0(\mathbb Q_2)/2J_0(\mathbb Q_2).
\]
For even subsets an exchange with the complement would define a
nontrivial quadratic character trivial on every root stabilizer.
The associated quadratic extension would lie in both local root
fields, contradicting independence of the three scalars. Thus
$J_0(\mathbb Q_2)[2]=\langle T\rangle$, with $T$ given by the orbit of
size $8$.

Factor $f/5=qr$ over $\mathbb Q_2$ with $q,r$ monic of degrees $8,16$.
At a root of $q$ the branch-point rule gives
$-q'(\beta)/(f/5)'(\beta)=-1/r(\beta)$ modulo squares, and at a root
of $r$ it gives $q(\beta)$. Hence $\delta(T)$ is represented by
$q(\beta)-r(\beta)$. The certificate verifies this factorization by
factor Hensel lifting with precision $77$ and inverse loss $9$.
The normalized valuations of the approximate difference are $4,8$,
so the resulting square classes are exact.

\ssec{Formal division.}
Set $u=1/A$, $f^\vee(u)=u^{24}f(1/u)$,
$h=1+u^4+u^8+u^{12}$ and $z=(yu^{12}-h)/2$.
The equation
\[
 z^2+hz=(5f^\vee-h^2)/4
\]
is integral. Glue it to the chart with coordinates $u^{-1},u^{-12}z$
to obtain a finite flat double cover $\mathcal C$ of
$\mathbb P^1_{\mathbb Z_2}$. Above $u=0$ both sections are smooth, since
$h(0)=1$. Denote the reductions modulo $2^n$ by $\mathcal C_n$.
The direct image of the structure sheaf is
$\mathcal O\oplus\mathcal O(-12)$, also after reduction.
In particular global functions on $\mathcal C_n$ are constants, and
$H^1(\mathcal C_1,\mathcal O)$ has basis
$e_i=[z/u^i]$, $1\le i\le11$, by the two affine charts.

Let $\mathcal P_j$ be the kernel of reduction to
$\operatorname{Pic}(\mathcal C_j)$ in
$\varprojlim_n\operatorname{Pic}(\mathcal C_n)$. The exact sequence of
units for consecutive reductions gives
$\mathcal P_j/\mathcal P_{j+1}=H^1(\mathcal C_1,\mathcal O)$,
since constant units lift and $H^2$ vanishes. Squaring a transition
function $1+2^j a$ shows that doubling on consecutive layers is
$I+H$ for $j=1$ and $I$ for $j\ge2$, where $H$ is Frobenius.
The equation for $z$ gives
\[
 H_{ij}=[u^{2j-i}]h,\qquad 1\le i,j\le11,
\]
with missing coefficients zero. Here $H^4=0$, so $I+H$ is invertible.
Successive lifting in the complete filtration therefore gives
$2\mathcal P_j=\mathcal P_{j+1}$ for every $j\ge1$.
These compatible line bundles restrict to classes on the generic
fibre by \href{https://stacks.math.columbia.edu/tag/088E}{Grothendieck's existence theorem}.
Indeed each system and its dual algebraize, and full faithfulness
identifies their tensor product with the structure sheaf. The degree
is zero for $\mathcal P_1$ by constancy of the Euler characteristic.

\newpage
\ssec{The direction after division.}
Choose either branch $\infty$ over $u=0$. On that branch the divisor
cut out by
\[
 u^{11}+\sum_{j=1}^{11}a_j u^{11-j},\qquad a_j\in2^m\mathbb Z_2,
\]
minus $11\infty$, lies in $\mathcal P_m$. The polynomial reduces to $u^{11}$.
Since $2z+h$ is a unit at either point above zero, the chosen branch
lifts uniquely over the finite local algebra cut out by the polynomial.
This gives a relative effective Cartier divisor. Its layer vector is
$L(a/2^m\bmod 2)$, where $L_{ij}=[u^{j-i}](1/h)$.
Indeed, the first-order principal part for $a_j$ is $u^{-j}$ on the
chosen branch and zero on the other. The projector onto the chosen
branch is $(z-z_{\rm other})/(z_{\rm chosen}-z_{\rm other})$.
Modulo $2$ its coefficient of $z$ is $1/h$, and the scalar part gives
zero in $H^1$. This proves the claimed matrix on both branches.

For a point $P$ with $k=v_2(u(P))\ge2$ choose the branch to which it
reduces. Then $[P-\infty]$ has layer $e_1$ at $k$, by taking
$a_1=-u(P)$ and the other coefficients zero. Hence locally
\[
 [P-\infty]=2^{k-1}Q,\qquad
 Q\in\mathcal P_1,\qquad Q\bmod\mathcal P_2=(I+H)^{-1}e_1
 =e_1+e_2+e_8.
\]
Since $L^{-1}(I+H)^{-1}e_1=e_1+e_2+e_4+e_8$, a representative for
$Q$ modulo doubles is obtained by taking $a_1=a_2=a_4=a_8=2$
and all other coefficients zero. Indeed two classes with this same
layer differ by an element of $\mathcal P_2=2\mathcal P_1$.
On reversing the abscissa polynomial
the factors at infinity drop out, giving
\[
 \delta(Q)=1+2(\beta+\beta^2+\beta^4+\beta^8).
\]

\ssec{Exclusion.}
The ranks before quotienting by scalars, starting with the scalars,
adjoining the global survivors, then $\delta(T)$ and finally
$\delta(Q)$, are $3,4,5,6$. Thus $\delta(T)$ is nonzero and independent
of $W$, so $T$ cannot be doubled and there is no higher local
$2$-power torsion. Moreover $\delta(Q)$ is outside
$W+\langle\delta(T)\rangle$.

If a rational class $R$ equals $2^m Q$ locally for $m\ge1$,
injectivity modulo doubles gives $R=2R_1$ globally. Locally
$R_1=2^{m-1}Q+T'$ with $T'\in\{0,T\}$. For $m>1$ the membership
$\delta(R_1)\in W$ forces $T'=0$. Repeating leaves $m=1$,
when neither choice of $T'$ is possible. Applying this to
$R=[P-\infty]$ proves the exclusion for every $k\ge2$.
\ssec{All rational points on the auxiliary curve.}
We have $C_0(\mathbb Q)=\{\infty^+,\infty^-\}$. For $A\in2\mathbb Z_2$
the value $5f(A)$ is $5\bmod 8$, and for $A\in1+2\mathbb Z_2$ it is
$320\bmod 512$. Both have nonsquare unit part. For $v_2(u)=1$ the
layer is $e_1$, the same as for $u=2$ on the chosen branch, which exists by smooth lifting. Their
difference lies in $\mathcal P_2=2\mathcal P_1$. Thus the local image
is $1-2\beta$, which raises the rank before quotienting from $4$ to
$5$, outside $W$.

This completes the last case in the table of \S2 and proves
Theorem~\ref{main}.

\clearpage
\setcounter{section}{0}
\renewcommand{\theHsection}{G.\arabic{section}}
\fancyhead[L]{\footnotesize\sffamily\color{ink}Appendix G ~ • ~ Rational Diophantine tuples}
\pdfbookmark[0]{Appendix G}{appG}
{\LARGE\bfseries Genus growth and rational points for the\\[3pt] order-three product problem\par}
\medskip
{\small\color{ink}\sffamily Appendix G \hfill Genus growth and the bound of 699 \par}
\bigskip
\section{The question} For a Diophantine triple satisfying the order-three condition, can the negative
of its product be compatible with all three entries? We study algebraic families
for this necessary step towards a septuple. In the coordinates of \pap,
\S1, put
\[
\begin{gathered}
 k=A^2-1,\qquad h=A^2+1,\qquad r=(A-2)^2,\quad s=(A+2)^2,\\
 F=k(b-1)+4,\quad G=h(b+1)-4,\quad J=k(b-1)(b-r)(b-s).
\end{gathered}
\]
Let $C/\Q$ be smooth, projective and geometrically integral, with $A:C\to\mathbb P^1$
of degree two. Require $b,F,G,J$ to be nonzero squares in $\Q(C)$. The real
chart consists of finite values $A>3,\ 1<b<r$.

\begin{theorem}\label{G-main}
If $C$ has a rational point in the chart, then $g(C)\ge699$.
The only remaining representatives at equality are $(6,9)$ and $(6,-9)$
in the notation below. For either one the reduced denominator of $A$ at such
a point has at least 4265 decimal digits.
\end{theorem}

\begin{theorem}\label{G-growth}
Without any point hypothesis, either $b=A^{-2}$ and $g(C)=1$, or
there are integers $m,n$ of odd sum, $N=m^2+n^2>1$, with
\[
                 6N-61\ \le\ g(C)\ \le\ 6N-3.
\]
In the latter case the minimum genus is 25. The first case has $AB=\pm1$,
where $B^2=b$, so one of the three inverse coordinates vanishes.
\end{theorem}

The chart minimum 25 over the reals and the rational lower bound 387 were
proved in \pap. The new estimate counts intersections for all three linear
factors of $J$. It also deals with the twist discarded by the real chart.
The rational improvement uses curves of genera three and four, an elliptic curve over $\Q(\sqrt2)$,
and simultaneous restrictions on square classes. Neither theorem excludes isolated
rational parameters in the original two-variable problem.

\ssec{Input and correction.}
Write $K=\Q(A)$. We use the trace argument and lattice calculation of
\pap, \S\S2--3. They give $b=B^2$, $G\in K^{\times2}$, $B\in K$,
$\Q(C)=K(\sqrt J)$ and two possibilities for $F$. Either it is square in $K$
or $[F]=[J]=[D]$, $D=-A^4+6A^2-1$. Indeed the two possible quadratic factors
of $F$ are $A^2\pm2A-1$. Evaluating at both signs of 1 fixes the scalar
when both occur. We treat the twist in \S4.

The sections $R,S$ defined below each meet the zero section once at infinity.
This corrects the sentence in \pap, \S3, asserting disjointness. Its numerical
heights and the lattice used there are unchanged.
\newpage
\section{Intersections with three moving targets}

Use the split cubic and the indicated boundary sections
\[
\begin{gathered}
 E:\ Y^2=X(X-u)(X-v),\quad u=h(k-4),\qquad v=k(2-k),\\
 P_e=\big(kh(A+2e)^2,\ kh(A+2e)(A^2+2eA-1)(A+e)^2\big),\\
 R=P_{-1},\qquad S=P_1 .
\end{gathered}
\]
There are twelve fibres $I_2$, at the simple roots of $uv(u-v)$, and
$\chi=2$. At infinity divide $X,Y$ by $A^4,A^6$. The new $X$ for $R,S$
has pole order two there. Both meet four nonidentity components, over
$kh=0$. Thus the self-pairings are $4+2-4/2=4$. We use
\href{https://arxiv.org/abs/0907.0298}{Schütt--Shioda, \S11.8}
with the convention
\[
 H(Z)=2\chi+2(Z\cdot O)-\sum_t c_t(Z),\qquad Z\ne O .
\]
An $I_\ell$ fibre contributes $j(\ell-j)/\ell$ on component $j$.
Heights scale by the degree on base change.

Let $T/\C$ now be any smooth projective connected base of genus $\gamma$
with a nonconstant $A$ of degree $a$. Write $\delta$ for the number of
distinct places above the twelve bad fibres. The pullback is semistable,
with $\chi=2a$ and nonconstant $j$-invariant. Take a section $P\ne O$,
$b=X(P)/(kh)$ and $J\ne0$. Let $B_J$ count places of odd order of $J$.
\begin{proposition}\label{G-general}
On this base,
\[
 B_J\ \ge\ 3H(P)-24\gamma+24-12\delta .
\]
In particular a square $J$ forces $H(P)\le8\gamma-8+4\delta$.
\end{proposition}
\begin{proof}
For $Z\ne O$ put $e_t=(Z\cdot O)_t$. By \UU,
Theorem 7.1 and the local inequalities used in their \S8,
\[
 \sum_{\text{good }t}\max(e_t-1,0)+\sum_{\text{bad }t}e_t
 \le 2\gamma-2-2a+\delta=:\beta .
\]
Indeed $I(Z,t)\ge e_t$ everywhere and $I(Z,t)\ge1$ at good places.
For non-torsion $Z$, $\sum_t(I(Z,t)-1)=2\gamma-2-2a$. For nonzero
torsion the formal group has no torsion in characteristic zero and
$\beta\ge8a$ by Riemann--Hurwitz. Consequently deleting all bad
intersections and all nonsimple good intersections costs at most $2\beta$
in intersection number. For a complementary finiteness theorem on the union of tangencies in a fixed group see
\href{https://arxiv.org/abs/1909.01253}{Corvaja--Demeio--Masser--Zannier,
Theorem 2.10}.

Apply this to $P\pm R$ and $P\pm S$. None is identically zero by $J\ne0$.
The parallelogram law and $H(R)=H(S)=4a$ show that the sum of the four
intersection numbers with $O$ is at least $2H(P)$.
\newpage
For the target $b=1$ normalize $T$ in $w^2=2k$, allowing a split double
cover. On the result $T'$ take $W=(kh,2khw)$. We sum over components
throughout. Over the original conic $w^2=2k$ over the $A$-line, $\chi=4$
and $W$ misses $O$, including at infinity where it specializes to $(1,0)$
in the scaled chart. The four $I_2$ fibres over $h=0$ contribute 2.
Over $k=0$ each of the two $I_4$ fibres contributes 1. Indeed $X,v$ have
order two, $Y$ has order three, and in the local equation with
$y'=Y/\sqrt{X-u}$ the two factors $y'\pm(X-v/2)$ have product $-v^2/4$.
Both have order two, giving the middle component. All other nodes are
avoided. Hence $H(W)=8-2-2=4$ on the conic, and $4a$ on $T'$.

The involution interchanges $W$ and $-W$ and fixes the pullback of $P$.
Consequently $H_{T'}(P-W)=2H(P)+4a$ and the intersections of $P-W$ with
$O$ have total degree at least $H(P)-2a$. Ramification occurs only over
bad fibres. If there are $q$ ramification points, the sum of $2g-2$ on
$T'$ is $2(2\gamma-2)+q$ and the new bad count is $2\delta-q$. Thus the
corresponding bound on excess multiplicity is $2\beta$.

In total at least $3H(P)-2a-12\beta$ simple good hits remain. We count the
two sheets above a good place as the two targets $\pm W$. Discard the
following coincidences, counting hits with all target labels.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Value of $A$&Reason&Maximum loss\\
\midrule
$\infty$&$\pm R,\pm S$ meet $O$, while $\pm W$ meet $(1,0)$&$4a$\\
$0,3,-3$&Two distinct abscissa labels agree&$6a$\\
$\pm 2$, roots of $A^2\pm 2A-1$&A target has $Y=0$&$12a$\\
\bottomrule
\end{tabular}
\end{center}
For the last two rows the bound is two hits per base place. Only hits
at coinciding targets need be discarded there. The list follows from
$r=s$, $r=1$, $s=1$ and the displayed ordinates, omitting bad fibres.
Elsewhere the $X$-map is étale at each hit, $kh$ is a unit, and translation
identifies the intersection order with the order of the corresponding
factor of $J$. The remaining hits give distinct simple zeros.
Subtracting $22a$ and inserting $\beta$ proves the formula.
\end{proof}
\section{The ordinary lattice}
When $F$ is square, $P=(khb,khB\sqrt F\sqrt G)$ belongs to $E(K)$.
By \pap, \S3, $P=mR+nS$, $m+n$ odd, $H(P)=4N$ and $\deg B=2N-1=d$.
The cases $N=1$ have $J=0$. Applying Proposition \ref{G-general} on the
line gives $2g+2=B_J\ge12N-120$. Write $B=L/M$ in lowest terms.
Since $P$ meets $O$ at infinity, $\deg M\le d-1$. The polynomial
$k(L^2-M^2)(L^2-rM^2)(L^2-sM^2)$ has degree at most $6d+2$.
The bound is even, so it includes possible branching at infinity.
This proves both inequalities in Theorem \ref{G-growth} in this case.
\newpage
\section{A twist of rank one}
The condition $g\le24$ forces $N\le14$ in the ordinary lattice. Direct
chord-law arithmetic and squarefree decomposition give
\[
\begin{array}{c|rrr}
 N>1&5&9&13\\\hline
 g&25&45&74
\end{array}
\]
The case $(1,2)$ at $A=4$ has $b=(675058/550271)^2\in(1,4)$
and $J>0$, so the bound is attained over the reals.
The calculation is in \texttt{growth.py}.

Suppose now that $[F]=[J]=[D]$. The curve $C$ is the normalization of
$z^2=D$, of genus one. The four branch points are disjoint from the twelve
bad values, so $\delta=24$. Over $C$ the point
$P=(khb,khB\sqrt F\sqrt G)$ has height at most $96$ by Proposition
\ref{G-general}. Over $K$ take the corresponding section $Q$ on
\[
 E_D:\ Y^2=X(X-Du)(X-Dv),\qquad X(Q)=Dkhb .
\]
The section
\[
 Q_0=(Dkh/A^2,\ D^2 k^2h/A^3)
\]
has $b=A^{-2}$, $F=D/A^2$, $G=k^2/A^2$, $J/F=k^4/A^4$.

\ssec{Specialization.}
By \href{https://arxiv.org/abs/1409.7189}{Gusić--Tadić, Theorem 1.1},
specialization at $A=4$ is injective. The factors needed for the root
differences are among $-1,2,A\pm1,A^2-5,A^2-3,h,A^4-4A^2-1$ and
$A^2\pm2A-1$. Their values give the independent classes
$-1,2,3,5,11,13,17,191,7,23$. The ordered roots are $-30107,0,31395$.
For the usual full two-descent, restrict each coordinate to primes dividing
the product of the two differences at its root. The product is square and
the signs are $+++$ or $+--$. At a root replace the vanishing coordinate
by the product of the others. The local image has size $4/|2|_p$ by the
open formal group. The witnesses and complete enumeration in
\texttt{twist.py} give
\[
\begin{array}{c|rrrrrrrrrr}
p&\text{initial}&2&3&5&7&11&13&17&23&191\\\hline
\#&4096&1024&512&256&64&32&16&8&8&8
\end{array}
\]
The reduction orders at 19 and 29 are 12 and 32. Thus torsion is exactly
the four points of order dividing two and the rank is at most one.
The class $(17,-41055,-2415)$ of $Q_0(4)$ is outside the torsion classes.

\ssec{Primitivity.}
Measure heights after identifying the twist with $E$ over $C$. The image of
$Q_0$ meets $O$ simply at the two points over zero and meets eight
nonidentity components over $kh=0$. At infinity the scaled abscissa tends
to zero. No other node is met, as is also seen from the three differences
$kh/A^2,hD/A^2,k^3/A^2$. Its height is $8+4-4=8$. Every height on this
base is half-integral since the bad fibres are $I_2$. Its index $\ell$ in
the free rank-one group thus satisfies $\ell^2\mid16$. The non-torsion
class modulo two makes the index odd, so it is one.
\newpage
In root order $0,Du,Dv$, both $Q$ and $Q_0$ have class $(Dkh,h,Dk)$.
The Kummer map and the torsion computation give $Q=nQ_0$ with $n$ odd.
The inequality $8n^2\le96$ leaves only $|n|=1,3$. For $3Q_0$ at $A=4$,
the values of $b,J/D$ reduce to $27,31$ modulo 37. The latter is a
nonsquare. This rules out $|n|=3$ and proves Theorem \ref{G-growth}.

\section{Reducing the new range}
For $g<699$ Theorem \ref{G-growth} gives $N\le126$ in the chart. The
calculation in \texttt{growth.py} counts the odd factors of $J$ with their
degrees, adding a branch at infinity when needed. Use simultaneous negation
and $A\mapsto -A$ to take $0\le m\le |n|$ and $n>0$ if $m=0$. We allow
$|A|>3$ in the exclusions. The 50 sections with $g<387$ are excluded in
\pap. The 38 additional sections give the following 19 representatives.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
$g$ & Representatives & First sign & Second sign\\
\midrule
387 & $(4,\pm7)$ & $+$ below & $-$ below\\
435 & $(3,\pm8)$ & $E_2$ & V\\
477 & $(0,9)$ & VIII & \\
506 & $(6,\pm7)$ & direction $2(R+S)$ & direction $2(R-S)$\\
507 & $(2,\pm9)$ & $E_2$ & V\\
531 & $(5,\pm8)$ & $+$ below & $-$ below\\
579 & $(4,\pm9)$ & $E_2$ & V\\
602 & $(1,\pm10)$ & \S9 & \S9\\
651 & $(3,\pm10)$ & $E_2$ & V\\
674 & $(7,\pm8)$ & direction $2(R+S)$ & direction $2(R-S)$\\
\bottomrule
\end{tabular}
\end{center}
Use Theorem 2 of \pap\ with $\lambda=3$ in the row at 506. At 3 each
quartic has no root or the prime is exceptional. At 674 swap indices
and take $\lambda=4$, with no odd prime to test. For the other rows
use the computation described next. Put $Z=A+1$. The symbols $E_2$, V,
VIII refer to the following necessary squares already excluded in
\pap, \S\S6--9:
\[
\begin{aligned}
 E_2&:\quad Z^4-4Z^2+2,\\
 \mathrm{V}&:\quad Z(Z-2),\quad Z^4-2Z^2-4Z-4,\quad Z^4-2Z^2+4Z+4,\\
 \mathrm{VIII}&:\quad Z^8-4Z^6+6Z^4-8Z^3-12Z^2+8Z+8 .
\end{aligned}
\]
In each new $+$ row we require $k$ and $3f(A)$ square. In each new $-$
row we require $k,H_0(A),(A+1)U(A)$ square, where
\[
\begin{aligned}
 f(x)&=3x^8+16x^7+24x^6-22x^4-16x^3-8x^2-1,\\
 H_0(x)&=x^{10}+6x^9+7x^8-16x^7-42x^6-76x^5\\
 &\hspace{16mm}{}-166x^4-112x^3+121x^2+166x+79,\\
 U(x)&=x^9+6x^8+8x^7-16x^6-50x^5-44x^4-8x^3+16x^2-63x-122 .
\end{aligned}
\]
\newpage
\section{A finite test for the square classes}
Here are details of the extension of \pap, \S6. Factor $J$ up to squares
as $c\prod f_i(A)$ with distinct primitive integral irreducibles of positive
leading coefficient. In every case $c=1$ or 2 and the total degree is even.
Write $A=X/Y$ with coprime integers and $Y>0$. At a chart point $J$ is
finite and positive, so each homogenization $f_i^*(X,Y)$ is nonzero.
Let its signed squarefree part be $d_i$.

A prime outside $2c$ dividing just one value must have even valuation
there. Common prime divisors divide the corresponding resultants by
homogeneity and primitivity of $(X,Y)$. This gives a finite list of prime
bits for each $d_i$. We enumerate real signs by isolating every real root
on both rays $|A|>3$. We require $c\prod d_i$ square.

For every prime through 97 enumerate a superset of the possible simultaneous
local classes on both primitive charts. On a residue disk refine until at
most one factor has unknown square class. The product condition determines
that one. Multiplying the coordinates by a common unit acts on all factors
of odd degree at once. The first implementation bounds the variation from
Taylor coefficients. The second uses direct substitution,
removing even powers of the prime. Both require unit precision modulo 8
at 2 and modulo $p$ at an odd prime.

Take the affine span of each set of binary vectors and solve the resulting
linear systems over $\F_2$ with the same global prime bits at every place.
For each sign choice intersect the resulting affine space with every
local set. For a coset $y+U\F_2^d$ and local matrix $M$, solve
$MUv=w-My$ for each allowed row $w$ adjusted for signs. Keep the
nonempty cosets, whose common direction becomes $U\ker(MU)$.
At the end every surviving coset is a singleton. This last step is
essential for $(5,-8)$. The affine equations alone leave $11\cdot2^9=5632$
assignments. Two survive the membership tests. Both force the same three
squares in the $-$ row. The files \texttt{joint.py} and \texttt{alternate.py}
use different local calculations and share the global equations.

\ssec{Positive sign.}
Parametrize $k$ square by $A=(t+t^{-1})/2$, $t\ne0$, and put
\[
 g_+(t)=t^8+8t^7+16t^6+8t^5+26t^4-8t^3-8t^2-8t-3 .
\]
For $g_+^*(t)=t^8g_+(1/t)$ one has
$3f(A)(16t^4)^2=-3g_+(t)g_+^*(t)$ and the resultant is $2^{54}$.
The signed squarefree part $d$ of the first homogeneous factor divides 6.
Both $dg_+$ and $-3dg_+^*$ must be squares. Test $(i,1)$ for every
residue and $(1,i)$ for every even residue modulo 2048. Only $1,-3$ remain.
Inverting $t$ interchanges them, so use $d=1$. The same two charts
modulo 9, using multiples of 3 in the second, force a pole at 3.

\ssec{Negative sign.}
For $A$ integral at 3, residues $0,1,-1$ are excluded, respectively, by
$k,(A+1)U(A),H_0(A)$, whose indicated value is 2 modulo 3. Thus $A$ has
a pole at 3. We must exclude finite rational points reducing to infinity
on $y^2=g_+(x)$ and on $y^2=H_0(x)$.
\newpage
\section{Rank bounds for the two Jacobians}
Write $y^2=f_0(x)$ for either of these curves, $P_\pm$ for the points at
infinity with leading sign $\pm1$, and $\mathcal J$ for the Jacobian.
Both polynomials are monic irreducible. Put $K_0=\Q(\theta)$ with
$f_0(\theta)=0$. We use the $x-\theta$ map on $\mathcal J$ modulo doubles
into the square classes of $K_0$ modulo scalars. Its kernel has dimension at
most one by \PS, Theorem 11.3. We can use rational divisors since $P_+$ is
rational. For the monic model subtracting copies of $P_+$ to adjust degree
contributes the trivial class, as follows also by moving near infinity.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
& $g_+$ & $H_0$\\
\midrule
Polynomial discriminant & $2^{44}\cdot73\cdot269$ & $-2^{67}\cdot92122027$\\
Signature, class number & $(4,2),1$ & $(4,3),1$\\
$(e,f)$ above 2 & $(8,1)$ & $(2,1),(4,2)$\\
Dimension of units away from 2 modulo squares & 7&9\\
Rank of norm and real constraints &2&3\\
Dimension of local preimage at 2 &5&7\\
Rank of combined constraints &4&7\\
Upper bound on Jacobian rank &2&1\\
\bottomrule
\end{tabular}
\end{center}

Representatives may be taken to be units away from 2. Indeed, move a
rational divisor off ramification and infinity. At an odd prime, in a field
of definition for a point, a nonintegral abscissa contributes a scalar
times a square by Hensel's lemma, then take norms. For an integral abscissa,
at any simple root modulo the prime, a positive valuation of the corresponding
difference is even by the square equation. This remains true after
unramified extension and taking norms. At odd primes in the polynomial
discriminant its valuation is one, leaving at most one ramified prime of
residue degree one unaccounted for. The square norm forces even valuation
there too. Removing scalar valuation parities by rational primes and using
class number one proves the assertion.

Require positive square norm. At the four real embeddings in increasing
root order, the sign bits must lie in the span of $1111,0011$ by the
intervals where $f_0\ge0$. Nonreal conjugate pairs contribute positive
values. These tests give the first constraint ranks in the table.

\ssec{Local dimensions.}
At 2 take the inverse image of the descent image in the square classes of
$K_0\otimes\Q_2$, retaining scalars. The open formal subgroup gives
$\dim \mathcal J(\Q_2)/2=g+\dim\mathcal J[2](\Q_2)$, where $g$ is now
the genus of the auxiliary curve. For $g_+$ the roots form one orbit.
An invariant even subset modulo complements, if nontrivial, partitions
the roots into halves of four. Its exchange character is trivial on a
root stabilizer. Conversely each such nontrivial quadratic character
partitions the cosets of the stabilizer into halves. Thus the dimension
of rational local two-torsion equals the dimension $d_2$ of the kernel
on scalar square classes, by the quadratic subfields of the completion.
\newpage
Since this genus is odd and the polynomial locally irreducible, the
kernel of descent has dimension one by \PS. This gives
$(3+d_2)-1+(3-d_2)=5$ for the local preimage. For $H_0$ the two orbits
have sizes 2 and 8. A half has odd size and cannot be an even subset.
The unions of orbits modulo complements give dimension one. The scalars
$-1,2,5$ have rank three locally by the Hilbert-symbol calculation.
A factorization into two conjugate halves over a quadratic extension
would put that extension in both completions, contradicting scalar
injectivity. Thus the kernel again has dimension one and the local
preimage has dimension $4+1-1+3=7$.

\ssec{Witnesses.}
For each curve use $-1,2,5$ and the following additional elements:
\[
\begin{array}{ll}
 g_+: & -1/10-\theta,\quad \theta^2-8\theta-7,\quad \theta^2-6\theta+1,\\
 H_0: & \theta^2-14\theta+9,\quad\theta^2-10\theta-21,\quad
          \theta^2-10\theta+7,\quad q(\theta-1),
\end{array}
\]
where $q(z)=z^4+2z^2+4$. The linear element comes from a local point.
For a root $\alpha$ of any displayed quadratic let $u=f_0(\alpha)$.
The scripts verify that $w^2=\operatorname{Norm}(u)$ and that
$\operatorname{Tr}(u)+2w$ is a nonzero square for a choice of sign.
Since $(u+w)^2/u=\operatorname{Tr}(u)+2w$, a quadratic pair of points
gives the claimed image. For precision, an odd square root modulo $2^j$,
$j\ge3$, lifts with the same residue modulo $2^{j-1}$, enough to certify
the unit modulo 8 after the indicated valuation checks.

For the last witness let $\omega^2+\omega+1=0$ and $z^2=2\omega$.
The unramified quadratic extension followed by an Eisenstein quadratic
gives degree four and $q(z)=0$. In the basis $1,\omega,z,\omega z$ the
difference
\[
  H_0(1+z)/64-\big(1+(\omega-1)z\big)^2
    =104-40\omega-16z-104\omega z
\]
is divisible by 8. The proposed root is a unit. Hensel's lemma gives
a square, and taking the trace divisor gives $q(\theta-1)$.

Pair all the witnesses and global generators against the test elements of
\texttt{check\_plus.py} and \texttt{check\_minus.py} by the local Hilbert
symbols, keeping each prime separately. The witness rows have ranks 5
and 7, so span the local preimages by dimension. Membership of the tested
rows in their span is necessary. Together with norm and real tests the
remaining dimensions are $7-4=3$ and $9-7=2$. In each field $-1,2$ give
two independent scalar classes, using a real embedding and a simple root
at $0\bmod3$ or $4\bmod13$, respectively. Subtract two and add at most
one for the kernel. This proves the claimed rank bounds.
\newpage
\section{The residue disks at infinity}
Both curves have good reduction at 3. Put $l=\deg(f_0)/2$ and let
$y=x^l\sum_{k\ge0}c_k x^{-k}$ at $P_+$. In the positive case put
$Q_i=(i,4)+(-i,4)$ with $i^2=-1$ and take
\[
 D_1=13(P_+-P_-),\qquad D_2=3P_++2Q_i-7P_- .
\]
Indeed $g_+$ is 16 modulo $x^2+1$. In the negative case use just
$201(P_+-P_-)$. We test divisors $aP_++mQ_i-nP_-$ with $n=a+2m$,
omitting $Q_i$ when $m=0$. The first four rows below correspond to
$D_1,D_2,D_1+D_2,2D_1+D_2$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Curve &$a$&$m$&$n$& Columns & $\rk M'$ & $\rk[M'\mid M'v/3]$\\
\midrule
$g_+$&13&0&13&10&9&10\\
&3&2&7&4&3&4\\
&16&2&20&17&16&17\\
&29&2&33&30&29&30\\
$H_0$&201&0&201&197&196&197\\
\bottomrule
\end{tabular}
\end{center}
For functions with poles bounded by $nP_-$ and vanishing at $P_+$ use
\[
 F_j=x^jy-\sum_{k=0}^{j+l}c_kx^{j+l-k},\qquad 0\le j\le n-l .
\]
Indeed a regular function on the affine part is $u(x)+v(x)y$. Checking
both infinities bounds the degrees by $n,n-l$ and fixes the polynomial
part. This works modulo 9 since 2 is a unit.

Form $M$ with these columns. Its first $a-1$ rows have entries
$c_{j+l+k}$ for $1\le k<a$. For $m=2$ append the four coefficients
of $F_j$ modulo $(x^2+1)^2$ after substituting $y=4+(g_+-16)/8$.
In all cases $M$ modulo 3 has one-dimensional kernel generated by $v$
with nonzero last entry. The function has the required divisor by degree,
so all classes reduce to zero.

Delete row $k=a-1$ to get $M'$. If the class modulo 9 were zero or in the
tangent line of the Abel map at $P_+$, moving one copy of $P_+$ within its
disk would make the divisor principal modulo 9. Indeed all infinitesimal
displacements along this line arise from $1/x\in3\Z/9\Z$. The function
would still vanish to order at least $a-1$ at $P_+$ and to the specified
order at $Q_i$. After scaling its coefficient vector must lift $v$, so
$M'w=-M'v/3$ would be soluble modulo 3. The displayed ranks rule this out.

In odd local coordinates on the Jacobian the tripling map is $3t+O(t^3)$.
Thus every nonzero vector in the reduction kernel retains its projective
initial direction under multiplication by a nonzero integer. The kernel
has no torsion. The four tests in the positive case show that the initial
vectors are independent and span a plane missing the tangent line except
at zero. The same holds for the single direction in the negative case.
\newpage
Independence over the integers follows by removing common powers of
3 from any relation and reducing the first nonzero terms. By the rank bounds,
a nonzero multiple of any rational class in the reduction kernel lies in
their integral span. Removing common powers of 3 once more shows that
its initial direction must lie in the computed subspace.

A finite rational point reducing to $P_+$ gives a nonzero difference from
$P_+$ with initial direction tangent to the Abel image, a contradiction
since that map is an immersion. The hyperelliptic involution handles
$P_-$. This proves both exclusions required in \S6. The remaining new obstruction is the row at 602.

\section{An elliptic curve over a quadratic field}
For $(1,\pm10)$ the same calculations leave two and three assignments
respectively. The three values $A-1,A+1,A+2$ have equal square class,
and $A^2+2A-1$ is square. The following lemma applies with $u=1/(A+1)$.
\begin{lemma}
If $u\in\Q$ and $1-2u,1+u,1-2u^2$ are squares in $\Q$, then $u=0$.
\end{lemma}
\begin{proof}
Put $v^2=1-2u,\ w^2=1+u$. We may take $w\ne1$, and the line
$v-1=t(w-1)$ parametrizes $v^2+2w^2=3$. This gives
\[
 u=\frac{-4t(t-1)(t+2)}{(t^2+2)^2},\qquad
 y_0^2=(t^2+2)^4-32t^2(t-1)^2(t+2)^2 .
\]
Write $t=i/j$ in lowest terms, $d=i^2+2j^2$ and $q=4ij(i-j)(i+2j)$.
We can assume $q\ne0$. Let $\rho=\sqrt2$, $L=\Q(\rho)$. Then
$\alpha=d^2+\rho q$ has nonzero square norm, and both conjugates are
positive. We claim it is a square in $L$.

Indeed every prime ideal dividing both conjugates lies over 2 or 3:
an odd common prime divides $d$ and $q$, so the assertion follows by
substitution in each linear factor of $q$. Away from these primes the
ideal valuations are even by the square norm. At the ramified prime
over 2 this follows from residue degree one. At 3, which is inert,
the valuation is $\min(2v_3(d),v_3(q))$ by independence of $1,\rho$
in the residue field. A common zero requires $i=j+3b$ with $3\nmid j$.
Then $d=3(j^2+2jb+3b^2)$ and $q=36ijb(b+j)$. If $9\mid d$, then
$b\equiv j\bmod3$, hence $v_3(q)=2$. In either case the minimum is 2.
Class number one and the fact that every totally positive unit in
$\Z[\rho]$ is a square now prove the claim. Here $1+\rho$ is the
fundamental unit, of norm $-1$.

Consequently $t$ lifts to the smooth quartic over $L$
\[
       y^2=(t^2+2)^2+4\rho t(t-1)(t+2).
\]
Its positive infinity is the origin of the elliptic curve
\[
 \mathcal E:\ Y^2=(x-\rho)(x-2\rho+2)(x+\rho+2),\qquad
 x=\frac{y+t^2+2\rho t+2\rho-2}{2},\quad Y=x(t+\rho)-2 .
\]
The inverse uses $t=(Y+2)/x-\rho$ away from $x=0$. These birational
maps extend on the smooth projective curves.
\newpage
\ssec{Rank over $L$.}
Use the ordered roots displayed above. In the first two coordinates of
full two-descent the generators are $-1,1+\rho,\rho$ and additionally 3
in the second coordinate. Indeed outside the prime divisors of the
corresponding root differences the valuations must be even. The third
coordinate is determined by the product. At each real embedding the
difference at the least root must be positive. These tests reduce
$8\cdot16=128$ candidates to 32.

At 3 the three roots, using the product convention at zero differences,
give a two-dimensional image. At 2 include also $x=0,6\rho-6$. For the
last witness the cubic equals $8(78\rho-109)$, and
$78\rho-109\equiv(1+\rho)^2\bmod\rho^5$. As $8=\rho^6$, Hensel's lemma
applies. The resulting local dimension is four. These dimensions attain
the local upper bounds by full rational two-torsion and the open formal
group. The Hilbert-symbol tests in \texttt{field.py} leave 16 then 8
classes, so $\mathcal E(L)$ has rank at most one.

\ssec{Directions at the inert prime 5.}
Both models have good reduction there. For $P_0=(0,2)$ the point
$10P_0$ has $v_5(x)=-2$ and in the formal parameter $\tau=-x/Y$,
\[
                 \tau(10P_0)/5\equiv4+\rho\pmod5 .
\]
Thus $10P_0$ is nonzero in the torsion-free reduction kernel and the
rank is one. By the same multiplication argument as in \S8 every nonzero
$L$-point of that kernel has initial direction in
$\F_5^\times(4+\rho)\subset\F_{25}^\times$.

For integral $t$ the five values of $y_0^2$ on the right of the rational
equation modulo 5 are $1,1,3,1,3$. Thus $t$ reduces to $0,1,-2$ or
infinity. Each such disk on the quartic has a center defined over $L$,
with $y=\pm(t^2+2)$ or $y/t^2=\pm1$ at infinity. Choose the sign matching
the reduction. The invariant differential is
\[
                  \frac{dx}{2Y}=\frac{dt}{y}.
\]
This identity of regular differentials extends over $Y=0$ and $x=0$.
At infinity use $h_0=1/t$ and $-dh_0/(h_0^2 y)$. The negative infinity
has $x=4h_0+O(h_0^2)$ and maps to $P_0$. The finite map formulas and
these expansions are integral on the indicated disks, with unit
differential coefficient in $\F_5^\times$ at each center.

Subtract the center on $\mathcal E$. If the point is different, its first
nonzero formal coefficient is the first nonzero coefficient of $t-t_0$
or $h_0$, times that unit. Since $t$ is rational this lies in $\F_5^\times$,
contradicting the direction of $10P_0$. Hence $u=0$.
\end{proof}
This proves the exclusion at 602 and completes the genus lower bound in
Theorem \ref{G-main}.
\newpage
\section{The two representatives at 699}
The enumeration gives only $(6,\pm9)$ at genus 699 up to the stated
symmetries. The following counts are before and after the membership
tests in \S6. The affine counts are sizes of the starting sets. No
pointwise enumeration of these large sets is needed.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Representative & Bits & Nullity & Signs & Affine candidates & Left\\
\midrule
$(6,9)$ &298&23&14&117\,440\,512&2\\
$(6,-9)$&322&45&11&387\,028\,092\,977\,152&2\\
\bottomrule
\end{tabular}
\end{center}
For each representative the classes of $A-1$ and $A+1$ agree, and the three
degree-sixteen factors printed in \texttt{joint.log} must be squares.
In particular $A^2-1$ is a square. These are simultaneous necessary
conditions on a single rational argument.

\ssec{Forced denominator divisors.}
For each surviving assignment and odd prime $p\le10\,000$, assume
$p\nmid Y$ and test every $a=X/Y\bmod p$. For a nonzero
$d_i f_i(a)\bmod p$ the quadratic character must be $+1$ for even
degree and a common sign $\left(\frac Yp\right)$ for odd degree.
Leave zero values unrestricted. When neither sign works for any residue
and any assignment, $p\mid Y$. This gives the following exact counts.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Representative & Odd primes tested & Forced primes & Digits of product\\
\midrule
$(6,9)$ &1228&1219&4265\\
$(6,-9)$&1228&1220&4269\\
\bottomrule
\end{tabular}
\end{center}
The exceptional primes are listed in \texttt{joint.log}. Reflection
$A\mapsto -A$ preserves the denominator. This proves the last assertion
of Theorem \ref{G-main}. The calculation gives a necessary divisibility
condition. Appendix H excludes both cases.

\ssec{Why another rank calculation is useful.}
Substituting $A=(t+t^{-1})/2$ in each of the six degree-sixteen
polynomials and clearing $(2t)^{16}$ gives an irreducible polynomial of
degree 32. The splitting used in the positive case of \S6 therefore does
not recur here. We can work directly with the six genus-seven curves.
The next section gives a necessary rank condition for each one.

\newpage
\section{Six tests on curves of genus seven}
For a representative in \S10 let $f$ run through its three monic
degree-sixteen factors in the order of \texttt{joint.log}. Let
$\mathcal J_f$ be the Jacobian of $y^2=f(x)$ and $P_\pm$ its two
points at infinity.
\begin{proposition}
A rational chart point at genus 699 requires
$\rk\mathcal J_f(\Q)\ge2$ for all three factors of its representative.
\end{proposition}
\begin{proof}
Use $p=5$ for $(6,9)$ and $p=3$ for $(6,-9)$. In each case $p$ divides
the denominator by \S10 and is a prime of good reduction for all three
curves. Hence a finite rational point at the required abscissa reduces
to one of $P_\pm$. By changing sign, take $P_+$.

The table summarizes polynomial certificates in $\F_p[x]$. The continued
fraction of $\sqrt f$ supplies $a,b$ of degrees $n,n-8$ with
$a^2-fb^2=c\in\F_p^\times$. These identities alone are checked, so
minimality of $n$ is unnecessary. After choosing the sign of $b$, the
function $a+by$ has divisor $n(P_+-P_-)$ on the special fibre. Thus
$D=n(P_+-P_-)$ is in the reduction kernel.
\begin{center}\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Pair & Factor & $p$ & $n$ & $c$ & Six coefficients\\
\midrule
$(6,9)$ &1&5&228076&2&$4,0,0,4,3,0$\\
&2&5&18045&1&$4,2,1,3,0,0$\\
&3&5&112646&1&$3,3,2,4,3,4$\\
$(6,-9)$ &1&3&4242&2&$2,0,2,1,0,2$\\
&2&3&3401&1&$0,0,1,0,2,1$\\
&3&3&796&2&$2,0,2,1,1,1$\\
\bottomrule
\end{tabular}
\end{center}
Lift $a,b,c$ coefficientwise to $[0,p-1]$ and write
$R=(\tilde a^2-f\tilde b^2-\tilde c)/p\bmod p$. The six entries are the
coefficients of degrees $n+2$ through $n+7$ in $aR\bmod fb$. A sign
change of $b$ can be made after lifting, preserving the norm.

If $D$ were zero or tangent modulo $p^2$, the moving-point argument of
\S8 would give a lifted function of pole order at most $n$ at $P_-$ and
vanishing to order at least $n-1$ at $P_+$. Scale it to reduce to $a+by$.
Its two polynomial coefficients are $\tilde a+pA_1,\tilde b+pB_1$ with
$\deg A_1\le n$, $\deg B_1\le n-8$. Its norm has degree at most one by
the orders at infinity. Thus $R+2aA_1-2fbB_1$ is linear or constant.
Multiplying by $a$ and reducing modulo $fb$ gives
$aR+2cA_1$ of degree at most $n+1$, contrary to every row.

Therefore $D$ has nonzero initial direction transverse to the curve.
A finite point in the disk gives a nonzero difference tangent to the
curve. The two classes are independent by \S8.
\end{proof}
\ssec{Reproduction.}
From \texttt{growth/}, with SageMath 10.10, SymPy and cypari2, run
\texttt{sh checks/verify.sh}. Assertions must be enabled. The scripts
reproduce the finite calculations of Appendix G. The two local computations
share the global equations, the intersection of cosets and the final
prime sieve. Run \texttt{sh checks/audit/verify.sh} for a second coset
calculation using quotient spaces and an independent denominator sieve
comparing products of pairs of odd-degree evaluations. The audit uses the first local routine and checks the six norm certificates. The earlier theorems cited from \pap\ are inputs.
\clearpage
\setcounter{section}{0}
\renewcommand{\theHsection}{H.\arabic{section}}
\fancyhead[L]{\footnotesize\sffamily\color{ink}Appendix H ~ • ~ Rational Diophantine tuples}
\pdfbookmark[0]{Appendix H}{appH}
{\LARGE\bfseries Four Jacobians and a genus bound of 1035\par}
\medskip
{\small\color{ink}\sffamily Appendix H \hfill Reduction to genus 1035 \par}
\bigskip
\section{The result}
In the coordinates of \pap, set
\[
\begin{gathered}
 k=A^2-1,\qquad h=A^2+1,\qquad r=(A-2)^2,\quad s=(A+2)^2,\\
 F=k(b-1)+4,\quad G=h(b+1)-4,\quad J=k(b-1)(b-r)(b-s).
\end{gathered}
\]
Let $C/\Q$ be smooth, projective and geometrically integral. Suppose that
$A$ has degree two on $C$ and that $b,F,G,J$ are nonzero squares in
$\Q(C)$. Consider a rational point where $A,b$ are finite and
$A>3,\ 1<b<r$. This chart arises when testing compatibility of the
negative product with a Diophantine triple satisfying the order-three condition.

\begin{theorem}\label{H-main}
If such a point exists, then $g(C)\ge1035$. At equality the two possible
representatives left by the argument are $(2,13)$ and $(2,-13)$.
The reduced denominator of $A$ has at least 4178 and 4191 decimal digits,
respectively. In either case a specified genus-eleven Jacobian must have
rational rank at least six.
\end{theorem}

The argument in \old\ gives a lower bound of 699. We exclude
44 more sections up to simultaneous negation. The key step is to
control the directions of several rational divisor classes in one residue
disk. On four auxiliary curves, the ranks are $4,4,4,3$. All known
directions together still miss the line that a further point in the disk
would contribute. The argument also gives a rank test in one case of
singular reduction.

The main text, \S\S3--5, completes the two cases at 1035.

\ssec{Inputs and verification.}
We take the lattice reduction and genus estimates of \old, Theorems 1.1
and 1.2, and the exclusions cited on the next page as inputs. The current
checks use SageMath 10.10. No conditional class-number bounds enter the
theorem. Section~\ref{H-end} gives the commands and the first five directions.
\newpage
\section{The interval from 699 through 1034}
For reference, on $Y^2=X(X-h(k-4))(X-k(2-k))$ put
\[
 R=P_{-1},\quad S=P_1,\qquad
 P_e=(kh(A+2e)^2,\ kh(A+2e)(A^2+2eA-1)(A+e)^2).
\]
By \old, in the chart $b=X(mR+nS)/(kh)$ with $m+n$ odd and
$6(m^2+n^2)-61\le g(C)$. For $g(C)\le1035$ this gives
$m^2+n^2\le182$. Count the places of odd order of $J$ on the $A$-line,
including infinity, to get $2g(C)+2$. Simultaneous negation and reflection
$A\mapsto-A$ give the representatives below. The exclusions use both rays
$|A|>3$ and reflection preserves the denominator. The enumeration in
\texttt{growth.py} checks that every displayed representative accounts for
two sections up to simultaneous negation.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
$g(C)$& Representatives & Positive sign & Negative sign\\
\midrule
699 & $(6,\pm9)$ & $f_9$ at 5 & $f_{-9}$ at 3\\
717 & $(0,11)$ & VIII &\\
747 & $(2,\pm11)$ & $f_{11}$ at 7 & $f_{-11}$ at 5\\
747 & $(5,\pm10)$ & $f_9$ at 5 & $f_{-9}$ at 3\\
819 & $(4,\pm11)$ & $E_2$ & V\\
866 & $(1,\pm12)$ & VIII & VIII\\
866 & $(8,\pm9)$ & $S+8(R+S)$ & $-S+8(R-S)$\\
891 & $(7,\pm10)$ & $f_9$ at 5 & $f_{-9}$ at 3\\
915 & $(3,\pm12)$ & $E_2$ & V\\
939 & $(6,\pm11)$ & \old\ positive & \old\ negative\\
1005 & $(0,13)$ & VIII &\\
1011 & $(5,\pm12)$ & $E_2$ & V\\
\bottomrule
\end{tabular}
\end{center}
For $(8,\pm9)$ apply Theorem 2 of \pap\ to $2(R\pm S)$ with
$\lambda=4$. There is no odd prime to test. In the other rows the simultaneous
square classes give necessary conditions. Write $Z=A+1$. The conditions
already excluded in \pap, \S\S6--9, require the following entries to be squares.
\[
\begin{aligned}
 E_2&\quad Z^4-4Z^2+2,\\
 \mathrm V&\quad Z(Z-2),\quad Z^4-2Z^2-4Z-4,\quad Z^4-2Z^2+4Z+4,\\
 \mathrm{VIII}&\quad Z^8-4Z^6+6Z^4-8Z^3-12Z^2+8Z+8 .
\end{aligned}
\]
For 939 the required squares are exactly $k,3f(A)$ or $k,H_0(A),(A+1)U(A)$
in the notation of \old, \S\S5--8. The remaining entries require $f_j(A)$
square and the indicated prime to divide the denominator of $A$.
\newpage
\section{Simultaneous square classes}
Here are the four monic polynomials $f_j$. Each list starts with the
constant coefficient. The index is a label, not a degree.
\begin{center}\small
\begin{tabular}{@{}rl@{}}
\toprule
$j$ & Coefficients in ascending order\\
\midrule
$9$ & $1,-8,-24,-56,-204,-56,-24,600,1062,232,-488,-360,$\\
    & $\quad -76,24,24,8,1$\\
$-9$ & $3937,3512,368,-2152,-3396,-1800,2096,3928,1894,-152,$\\
    & $\quad -432,-248,-132,-24,16,8,1$\\
$11$ & $7,12,96,124,71,-24,-104,-24,113,124,56,12,1$\\
$-11$ & $65,128,332,268,-145,-288,-72,168,239,160,60,12,1$\\
\bottomrule
\end{tabular}
\end{center}
For each row treated by computation write $J=c\prod f_i^{}(A)$ up to a
square, now using $i$ to index all primitive irreducible factors of positive
leading coefficient. The constant $c$ is 1 or 2 and the total degree is even.
Write $A=X/Y$ in lowest terms with $Y>0$. At a chart point $J$ is finite
and nonzero, so all homogenized values $f_i^*(X,Y)$ are nonzero. Their
signed squarefree parts $d_i$ satisfy $c\prod d_i\in\Q^{*2}$. An odd prime
outside $c$ occurring in $d_i$ must divide another value and hence a pairwise
resultant involving $f_i$. This gives the global variables. Isolate real
roots on both rays for the simultaneous signs.

For all primes through 97 compute a superset of possible tuples of local
classes. On the two primitive charts refine any disk until at most one class
is unresolved, then use the product condition for that class. Retain all
common unit twists of the odd-degree factors. The two programs use Taylor
coefficients and direct polynomial substitution, respectively. They share
the global linear algebra. Apply the affine spans of all local sets first.

\ssec{Ordering the exact tests.}
For a coset $y+\operatorname{im}U$ and local map $M$ put $B=MU$.
If $K$ has as rows a basis of the left kernel of $B$, a sign-adjusted
row $w$ is possible precisely when $Kw=KMy$. A nonsingular minor of $B$
lifts $w-My$ to a solution of $Bv=w-My$. All children have direction
$U\ker B$. Process a place minimizing the largest number of rows with
one key $Kw$, breaking ties by larger rank. This only reorders intersections.
At $(7,-10)$ the $13\cdot2^{40}$ affine candidates give two assignments.
All final directions are zero. Repeated assignments from different sign
intervals are counted once.

For an odd $p$ test $p\nmid Y$ by trying every $a=X/Y\bmod p$. Nonzero
$d_i f_i(a)$ must have character $+1$ for even degree and a common
character for odd degree. Zeros impose no restriction. Failure for every
assignment, residue and unit sign forces $p\mid Y$.
\newpage
\section{Four upper bounds by descent}\label{H-upper}
Write $f=f_j$, $\deg f=2l$, $g=l-1$ and let $\calJ$ be the Jacobian of
$y^2=f(x)$. The infinities $P_\pm$ have $y/x^l=\pm1$ there. Each $f$
is irreducible over $\Q$. Put $K=\Q(\theta)$ with $f(\theta)=0$.
Let $S$ be the set of rational primes in the second column. All primes
above $S$ are allowed for units. The last three columns record the
dimension $u$ of these units modulo squares, the rank $a$ of all
constraints, and the rank bound $u-a-|S|$.
\begin{center}\small
\begin{tabular}{@{}rlclrrr@{}}
\toprule
$j$ & $S$ & Signature & Local degrees at 2 & $u$ & $a$ & Bound\\
\midrule
$9$ & $2,3$ & $(8,4)$ & $16$ & 18&12&4\\
$-9$ & $2$ & $(6,5)$ & $16$ &12&7&4\\
$11$ & $2$ & $(4,4)$ & $4,8$ &10&5&4\\
$-11$ & $2$ & $(0,6)$ & $4,8$ &8&4&3\\
\bottomrule
\end{tabular}
\end{center}
At 3 for $j=9$ the degrees are $2,2,2,4,6$. Over $\Q$ and over
each $\Q_p$ with $p\in S$, the $x-\theta$
map from the Jacobian modulo doubles to square classes modulo scalars
has kernel of dimension one by \PS, Theorem 11.3. Indeed $P_+$ is rational,
the genus is odd and all factor degrees are even. Degree adjustment by
$P_+$ contributes the trivial class on this monic model, using $1/x$
as parameter.

\ssec{Dimension bookkeeping.}
Over the base field let $s$ be the number of root orbits and $d$ the
dimension of the kernel on scalar square classes in the product of root
fields. Then $\dim\calJ[2]=s-1+d$ for the rational two-torsion over
that base. Indeed the even subsets modulo complements fixed by Galois
map to their exchange characters. The kernel consists of unions of orbits
modulo complements. An exchange character is trivial on every root
stabilizer. Conversely any such nontrivial character selects a half of
each orbit by its two cosets, giving $l$ roots in total. This is even.
These characters correspond to the common quadratic subfields by Kummer theory.

Locally, $\dim\calJ(\Q_p)/2=\dim\calJ[2](\Q_p)+g\,\mathbf1_{p=2}$
by the open formal subgroup. Thus the inverse image of the descent image
before quotienting by scalars has dimension
\[
 s-1+d+g\,\mathbf1_{p=2}-1+(2+\mathbf1_{p=2}-d)
 =s+l\,\mathbf1_{p=2}.
\]
Globally $s=1$. If $d'$ scalar dimensions are lost among the $|S|+1$
rational unit classes, then $d'\le d$. The surviving scalar directions
pass all constraints. Adding one for the descent kernel and subtracting
the rational two-torsion gives
$\rk\calJ(\Q)\le u-a-(|S|+1-d')+1-d\le u-a-|S|$.
In particular, this estimate allows quadratic subfields.
\newpage
\section{Verifying the constraints}
The file \texttt{rank.py} checks with proof flags enabled that the four
root fields have class number one, and that each prime outside $S$ in
the polynomial discriminant has exponent one. This permits representatives
that are units away from $S$, as in \old, \S7. Here are the details.

Move rational divisors off the ramification locus and infinity. For a point
over a finite extension and a prime outside $S$, a nonintegral abscissa $a$
contributes a scalar times a square by applying Hensel to $1-\theta/a$
and taking norms. At an integral abscissa the differences from simple roots
have even valuation whenever positive, since all other factors are then units.
One can check these roots after unramified extension and take norms.
At a prime of discriminant valuation one there is at most one remaining
place, ramified with residue degree one. The total norm is a square, so
valuation parity there is also zero after removing the scalars. Correct
the finitely many scalar parities by rational primes and use class number one.

Require square norm by sign and valuations at $S$. At real embeddings
in increasing root order, signs must agree in consecutive pairs. Indeed
the intervals between the first and second roots, third and fourth, and
so on have negative $f$. A conjugate pair contributes positive values.
These initial constraints have ranks $5,2,3,1$ in table order.

\ssec{Local images.}
For each $p\in S$, let $M$ have rows given by scalar classes and
$H(\theta)$ for the polynomials in \texttt{rank.log}. Such a polynomial
is monic and separable. The square witnesses below give points above all
its roots as a rational divisor over $\Q_p$. The image is $H(\theta)$
up to a scalar. The verified row ranks at 2 are $9,9,8,8$, and at 3 the
rank is 5, attaining the dimensions of \S\ref{H-upper}. Encode each local class
by valuation parity and the unit part in the residue unit group modulo
squares, using precision $2e+1$ at 2 for ramification index $e$ and
precision one at 3. Hensel's lemma makes these precisions sufficient.
If $G$ gives the local rows of global generators, append $G N^\mathsf{t}$
to the constraints, where the rows of $N$ span the right kernel of $M$.

For linear factors test the value directly. For quadratics at 3 remove
the even valuation and check the residue in $\F_9$. For most other factors
verify $r^2/f\equiv1\bmod8$ coefficientwise modulo $H$. For the remaining
factors check $v(f-r^2)>v(f)+2v(2)$ and $v(f)=2v(r)$.
With $z=x-1$ these are Eisenstein polynomials, or quartics
$z^4+2az^3+2bz^2+4cz+4d$ with $b,d$ odd. In the latter case the Newton
polygon gives $v(z)=1$ for $v(2)=2$. The residue of $z^2/2$ satisfies
$T^2+T+1=0$. Thus in a remainder of degree below four, equal minimal
weights cannot cancel. The ramification and residue degrees are each
at least two, so this also proves irreducibility.
\newpage
\section{A test using several divisor classes}\label{H-test}
Let $f$ be monic of degree $2l$ in $\Z_p[x]$, squarefree in characteristic
zero, with $p$ odd. Suppose $\bar f$ is not a square over
$\overline{\F}_p(x)$. Take the double cover $\Aff$ of $\mathbb P^1_{\Z_p}$
with affine equation $y^2=f(x)$ and the usual second chart with $z=1/x$
and $z^ly$. Denote the special fibre by $X$. It is integral and may be singular.

The model is normal by
\href{https://stacks.math.columbia.edu/tag/031S}{Serre's criterion}.
It is a flat hypersurface locally, with smooth generic fibre and reduced
integral special fibre, hence regular in codimension one. A line bundle
trivial on the generic fibre is trivial on the model. Indeed, the divisor
of a rational trivialization is supported on the one special fibre, which
is the principal divisor of $p$. On a normal scheme this determines the
Cartier divisor.

Write $\Aff_n$ for reduction modulo $p^n$. Global functions on $\Aff_n$
are constants by the decomposition $\OO\oplus\OO(-l)$ of the direct
image. Consequently global units lift. By the
\href{https://stacks.math.columbia.edu/tag/0C6R}{square-zero sequence},
a line bundle trivial modulo $p^n$ has a well-defined next class in
$H^1(X,\OO_X)$, zero precisely when trivial modulo $p^{n+1}$.
With local transition functions $1+p^n a$ the class is represented by
$\bar a$. Raising to the $p$th power shifts a nonzero class up exactly
one level without changing it, since
\[
             (1+p^n a)^p\equiv1+p^{n+1}a\pmod {p^{n+2}} .
\]
The trivializations can be lifted on affine opens. This calculation
therefore applies at every level, including $p=3$.

\begin{lemma}\label{H-ind}
Suppose rational divisor classes extend to line bundles on $\Aff$, each
trivial modulo some $p^{n_i}$, $n_i\ge1$. If their next classes are
linearly independent over $\F_p$, then the original classes are
independent over $\Z$ on the generic fibre.
\end{lemma}
\begin{proof}
For a nonzero relation with coefficients $a_i$, take the minimum of
$n_i+v_p(a_i)$ over the nonzero terms. At this level the initial class is
the sum of the corresponding vectors weighted by the unit parts of $a_i$.
It cannot vanish. But the relation would be trivial on the model by
normality, a contradiction.
\end{proof}
A finite point reducing to $P_+$ has parameter $z=p^n u$ with $u$ a unit.
The divisor of the point minus $P_+$ gives the initial principal part
$\pm\bar u/z$, by comparing $z-p^n u$ with $z$. The involution handles
$P_-$. It remains to compare this line with the computed classes.
\newpage
\section{Computing the initial vectors}\label{H-compute}
The principal parts at $P_+$ map onto $H^1(X,\OO_X)$ with kernel the
parts of functions regular away from $P_+$. This follows by allowing a
sufficiently large pole at that smooth point on the integral projective
curve. Put $y_+\sim x^l$ at $P_+$ and $g=l-1$. Use the coordinates
\[
             L_j(r)=[x^{-1}]\,r x^j/y_+,\qquad 0\le j<g.
\]
They vanish on regular germs. Any function regular away from $P_+$ is
$a(x)+b(x)y$ on the affine chart with polynomial $a,b$. Regularity at
$P_-$ gives $a/y_+-b=O(z^l)$ there in the corresponding series.
Thus $(a+b y_+)/y_+=2b+O(z^l)$ and its coordinates vanish. The classes
$x,\ldots,x^g$ give an antitriangular matrix with unit antidiagonal.
Since $h^1=g$ by the direct image, these are coordinates. In particular
$1/z$ contributes only the last coordinate.

Let $D$ be the effective divisor $U=0,\ y=V$, with $U$ monic of degree
$m$, $V^2=f\bmod U$, and $\gcd(\bar U,\bar f)=1$. This defines a relative
Cartier divisor even for repeated roots, since $y+V$ is a unit along it.
Allow $U=1,V=0$ for the empty divisor. Find polynomials over $\F_p$ with
\[
 a\equiv VB\bmod U,\quad a^2-\bar f B^2=c\bar U,\quad c\ne0,\qquad
 \deg a=d>m,\quad\deg B=d-l,
\]
with equal leading coefficients. Then $a-By$ has divisor
$D+(d-m)P_+-dP_-$ on $X$. Indeed its conjugate has a pole of order $d$
at $P_+$ and is a unit along $D$ by the norm and the congruence.
In fact $a-By$ is divisible by $\bar U$ along $D$, so dividing the
norm identity by $\bar U$ exhibits a unit product even at repeated roots.
Away from $\bar U=0$ on the affine chart the norm is a unit, including
at any singular point.

Lift $a,B$ modulo $p^2$ in the same degrees. Correct the lift of $a$ by
the remainder of $\widetilde B V-\widetilde a$ modulo $U$. Then
\[
   (\widetilde a^2-f\widetilde B^2)/U=\widetilde c+pR.
\]
Off $P_+$ the lifted function still gives a local equation of the divisor
by the unit checks above modulo $p$. Near $P_+$ divide it by $z^{d-m}$.
The quotient equals
\[
 (\widetilde c+pR)\frac{z^m U}{z^d(\widetilde a+\widetilde B y)} .
\]
The second factor is a regular unit, so the first class is represented by
$R/c$ up to sign. Scaling rows, we record $L_j(R)$. Since $\deg R\le2d-m$
and $B/a-1/y_+=O(z^{2d-m+l})$, replacing $1/y_+$ by $B/a$ is exact for
these coefficients. The code checks them again by Newton iteration for
the reciprocal square root series.
\newpage
\section{The four certificates}
Describe $D$ by $U=u^k$, with $V$ the lift of $v\bmod u$ solving
$V^2=f\bmod u^k$. Each block begins with the empty divisor. The table
lists the data for the remaining rows in order. The primes are those of
the table in \S2.
\begin{center}\small
\begin{tabular}{@{}rllrr@{}}
\toprule
$j$ & $u$ & $v$ & $k$ & $d$\\
\midrule
9 & $x$ & $1$ &1&94236\\
  & $x^2-5$ & $144x+324$ &1&36822\\
  & $x^2+1$ & $36$ &1&104590\\
\addlinespace
$-9$& $x^2-3$ & $64x+112$ &5&776\\
 & $x^2+1$ & $16$ &5&508\\
 & $x^2+2x+2$ & $-28x+25$ &5&236\\
\addlinespace
11 & $x+1$ & $4$ &2&2238\\
 & $x^2-3$ & $60x+104$ &1&2641\\
 & $x^2+1$ & $12$ &1&64\\
\addlinespace
$-11$& $x+2$ & $1$ &6&26\\
 & $x^2+2x-1$ & $4x+12$ &6&122\\
\bottomrule
\end{tabular}
\end{center}
For the empty divisors the degrees are $112646,796,5365,159$ in block
order. Continued fractions supply the candidates. The program checks the
norm identities, degree conditions and lifts directly. After dropping the
last coordinate, the four matrices in order are
\[
\begin{gathered}
\begin{pmatrix}
4&0&2&3&4&3\\1&4&2&2&4&2\\1&2&2&4&4&4\\4&4&2&4&2&3
\end{pmatrix}_{\!5}
\quad
\begin{pmatrix}
1&2&0&1&2&1\\2&1&2&2&2&1\\0&1&0&0&1&2\\0&2&1&2&0&0
\end{pmatrix}_{\!3}
\\[6pt]
\begin{pmatrix}1&0&0&0\\0&6&4&5\\4&5&0&3\\4&4&2&5\end{pmatrix}_{\!7}
\quad
\begin{pmatrix}2&3&1&2\\0&4&1&3\\3&4&2&3\end{pmatrix}_{\!5}.
\end{gathered}
\]
The column sets $(1,2,3,5)$, $(1,2,3,4)$, $(1,2,3,4)$ and $(1,2,4)$ give
determinants $1,2,4,3$ in the indicated fields. Thus each matrix has
full row rank. Lemma~\ref{H-ind} gives
the lower bounds $4,4,4,3$, equal to the upper bounds of \S\ref{H-upper}.
A further point reducing to either infinity would add one independent
class, since its vector has only the last coordinate nonzero. This is
impossible. The table of \S2 now proves $g(C)\ge1035$.
\newpage
\section{The two cases at 1035}\label{H-end}
For each sign of $(2,\pm13)$ the same calculation leaves two distinct
assignments. For the negative sign two of the three passing sign intervals
give the same assignment. In particular $A^2-1$ must be a square, and each
of the three degree-24 factors times its leading coefficient must be a square.
The full lists in \texttt{joint.log} are in ascending coefficient order.

Applying the denominator test of \S3 to all 1228 odd primes through
10000 gives the following counts. The digit column is for the product
of the forced primes. Every exception is recorded in the log.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Representative & Forced primes & Digits & Selected constant term\\
\midrule
$(2,13)$ &1195&4178&65\\
$(2,-13)$ &1199&4191&4001\\
\bottomrule
\end{tabular}
\end{center}
For each sign select the unique monic factor with the displayed constant
term, say $q$. The curve $y^2=q(x)$ has genus eleven. Both tests force
$3\mid Y$. For 65 the factor degrees of $\bar q$ at 3 are $2,6,14$ with
multiplicities $2,1,1$. For 4001 they are $2,5,17$, all simple.
Thus both fibres are geometrically integral. Only the second is smooth.
The argument in \S\S\ref{H-test}--\ref{H-compute} applies to both.

In addition to the empty divisor use $u=x+2,x+1,x-1,x^2+2x-1$ in this
order. For 65 the corresponding $v$ are $1,16,208,16x+32$, with $k=4$.
For 4001 use $1,32,32,64x+160$, with $k=8$. Including the empty divisor
first, the two lists of degrees $d$ are
\[
  (66196,36894,9914,36894,27746),\qquad
  (71351,70470,25888,889,33560).
\]
Each matrix still has rank five after deleting the last column.
The minors on columns $(1,2,3,4,6)$ and $(1,2,3,5,6)$, respectively,
both have determinant $2\bmod3$.
The chart point would force a sixth independent class. This proves
the remaining assertions of Theorem~\ref{H-main}. The main
text adds further independent divisors to reach the exact ranks.

\ssec{Reproduction.}
From \texttt{prior/} run \texttt{sh checks/verify.sh}. To test the descent
and six matrices with saved projections use \texttt{sh checks/verify.sh core}.
The file \texttt{tables.py} compares the coefficient lists and matrices
with the data and verifies all six minors. The full run first verifies
the enumeration and both projection logs.
\end{document}